\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\usepackage{booktabs}
\usepackage{tikz}
\definecolor{ink}{HTML}{164F63}
\definecolor{warm}{HTML}{B34018}
\usepackage[final,expansion=false]{microtype}
\usepackage[letterpaper,margin=1.10in]{geometry}
\usepackage[hidelinks]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-\do\_\do\/\do\.\do0\do1\do2\do3\do4\do5\do6\do7\do8\do9\do a\do b\do c\do d\do e\do f}
\hypersetup{
  pdftitle={Charged grid supports and bounded-degree flag complexes},
  pdfauthor={Fereydoun Memarzanjany},
  pdfcreator={},
  pdfproducer={}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\F}{\mathbb{F}_3}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\HF}{\operatorname{HF}}
\newcommand{\TC}{\operatorname{TC}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\sd}{\operatorname{sd}}
\newcommand{\starv}{\operatorname{star}}
\newcommand{\Zrel}{\mathsf{Z}}
\newcommand{\lsem}{[\![}
\newcommand{\rsem}{]\!]}
\newcommand{\Ed}{\mathsf{Ed}}
\newcommand{\Cf}{\mathsf{Cf}}
\newcommand{\EB}{\mathsf{EB}}
\newcommand{\VB}{\mathsf{VB}}
\newcommand{\Inc}{\mathsf{Inc}}
\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\dist}{dist}

\title[Charged grid supports and flag complexes]{Charged grid supports and bounded-degree flag complexes}
\author{Fereydoun Memarzanjany}
\date{January 2, 2027}

\begin{document}

\begin{abstract}
For $t$ prescribed faces of a three-dimensional grid box, one edge set must support, modulo gradients, every cochain whose curl vanishes elsewhere. Over any nonzero abelian group we determine the maximum, over face sets, of the minimum support size. For side vertex counts $2\le s\le m\le n$ it is $\lfloor t^2/4\rfloor$ for $t<s$ and $s\lfloor m/2\rfloor$ at $t=s$. We deduce sharp central support bounds for ternary charged grids through orbit size $3^{s+1}$. Over all cubes the exact maximum at orbit size $3^h$ is $a\lfloor a/2\rfloor$ with $a=\max(h-1,0)$. Side-$L$ cubes have counting width $\Theta(L^2)$. For fixed choiceless set syntax, distinguishing the charges costs $3^{\Omega(L)}$ trace objects on each input under arbitrary finite cutoffs. A double sweep achieves $3^{O(L)}$ with suitable cutoffs. We transfer lower bounds to bounded-degree flag complexes and graph sections.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Choiceless polynomial time with counting ($\mathrm{CPT}$ here) evaluates deterministic operations on hereditarily finite sets built symmetrically over the atoms of an unordered finite structure, subject to resource bounds on the number of stages and active objects~\cite[Sections~4.8 and~5.1]{bgs1999}, \cite[Section~2]{ls2024}. When a noncommuting automorphism group $H$ acts on a structure with a large abelian center $K$, bounding the $H$-orbit of a hereditarily finite object constrains how many coordinates of $K$ that object can detect. Quantifying this constraint sharply---and determining the true evaluation cost on the underlying unordered structures without assuming a separation theorem---links discrete cochain filling on cubical boxes, variable width in counting logic, symmetry-preserving dynamic programming, and homological or fundamental-group promises on low-dimensional simplicial complexes.

The starting point of this paper is the family of three-dimensional ternary charged-grid structures introduced in the September 2026 OpenAI preprints~\cite{openaiCPT2026,openaiWSC2026}. On a box grid with vertex set $V$, directed positive unit edges $E$, and oriented unit squares $F$, the charged-box group $H = P \times K$ is a central extension of $P = (\F^2)^F$ by the divergence-free circulation space $K = \ker\partial \le \F^E$. Each edge block $Y_e$ consists of states $(e, u, z)$ recording a pair in $\F^2$ on each square incident to $e$ together with a scalar $z \in \F$; each vertex block $X_v$ consists of configurations selecting one compatible state on each edge of $\starv(v)$ whose signed scalar divergence equals a hidden charge $b_v \in \F$. The global obstruction is simple. Scalar divergences sum to zero, and this is the only condition for a compatible choice, by solving on a spanning tree. The challenge is to test it without choosing scalar origins. The relational input $\A_b$ exposes only eight binary relations (Definition~\ref{def:charged-grid}), hiding all grid coordinates, edge orientations, and scalar origins.

Our first main result solves the underlying simultaneous cochain support problem on an arbitrary rectangular box through the threshold where a dual face path first crosses between two opposite boundary walls. Throughout, let $V_{m,s,n} = \{0,\dots,m-1\}\times\{0,\dots,s-1\}\times\{0,\dots,n-1\}$ denote a three-dimensional grid box with $2 \le s \le m \le n$ (the shortest side is along the second axis). For any nonzero abelian group $G$ and edge cochain $\ell \in G^E$, let $D\ell \in G^F$ be its curl around positively oriented unit squares, and say that $\ell'$ represents $\ell$ modulo gradients if $\ell' - \ell$ takes the form $u(w) - u(v)$ on each directed edge $v \to w$. For $A \subseteq F$, define $c_G(A)$ to be the least cardinality of an edge subset $T \subseteq E$---chosen from $A$ alone, before inspecting $\ell$---such that every $\ell \in G^E$ with $\supp(D\ell) \subseteq A$ admits a representative modulo gradients supported on $T$. Put
\begin{equation}\label{eq:worst-support}
  C_{m,s,n}(t) = \max_{\substack{A \subseteq F \\ |A| = t}} c_G(A).
\end{equation}

\begin{theorem}[Sharp common cochain support through the first crossing]\label{thm:first-crossing}
Let $2 \le s \le m \le n$ and let $G$ be any nonzero abelian group. Then $C_{m,s,n}(t)$ is independent of $G$ for $0 \le t \le s$ and equals
\begin{equation}\label{eq:first-crossing}
  C_{m,s,n}(t) =
  \begin{cases}
    \lfloor t^2/4 \rfloor & \text{if } 0 \le t < s,\\
    s\lfloor m/2 \rfloor & \text{if } t = s.
  \end{cases}
\end{equation}
More precisely, there is a single edge set $T \subseteq E$ depending only on $A$ (and independent of $G$) of size $|T| \le \lfloor |A|^2/4 \rfloor$ for any $A \subseteq F$ of arbitrary cardinality whenever no connected component of the dual edges of $A$ in $[0,m]\times[0,s]\times[0,n]$ meets two opposite outer walls. At $|A| = s$, any wall-to-wall crossing forces $\check{A}$ to be a single straight dual segment along an axis of length $s$; in transverse coordinates $(u,v) \in \{1,\dots,m-1\}\times\{1,\dots,n-1\}$, its exact common support cost is $c_G(A) = s\min(u, m-u, v, n-v)$.
\end{theorem}

Combining Theorem~\ref{thm:first-crossing} with a scalar-extension isotropy bound on the entire annihilator of a central point stabilizer (Lemma~\ref{lem:union}) and an averaged double-slice filling above the crossing threshold on cubes (Lemma~\ref{lem:cube-slice}) yields both the exact fixed-box central support extremum through $h = s+1$ and the exact universal cube extremum at every orbit exponent $h \ge 0$. For any action of $H$ on a set $X$, every finite orbit has cardinality $|Hx| = 3^h$ ($h \in \NN$) because $H$ is a finite $3$-group. An \emph{edge $K$-support} of $x \in X$ is an edge subset $T \subseteq E$ whose pointwise flow stabilizer $K_T = \{k \in K : k|_T = 0\}$ fixes $x$; on $\HF(\A_b)$, an \emph{atom $K$-support} is a set of atoms whose pointwise stabilizer in $K$ fixes $x$. Let $M_{m,s,n}(h)$ denote the largest minimum edge $K$-support among all points $x$ of all $H$-sets on the $m \times s \times n$ box satisfying $|Hx| = 3^h$. In maxima over boxes we include only boxes on which such an orbit exists. Equivalently one can take the maximum over all realized pairs of a box and a point.

\begin{theorem}[Fixed-box and universal cube central support extrema]\label{thm:central-support}
Let $H = P \times K$ be the ternary charged-box group of Section~\ref{subsec:grid-group}.
\begin{enumerate}
\item \emph{(Fixed rectangular box.)} On a box with side vertex counts $2 \le s \le m \le n$, one has
\begin{equation}\label{eq:fixed-box-orbit}
  M_{m,s,n}(h) = C_{m,s,n}(\max\{h-1, 0\}) \qquad (0 \le h \le s+1),
\end{equation}
and the same maximum holds on $\HF(\A_b)$ whether supports are restricted to edge atoms or allowed to use both edge and configuration atoms. Consequently, for every fixed $h \ge 3$, setting $s = h-1$ and letting $m = n \to \infty$ gives $M_{m,s,n}(h) = (h-1)\lfloor m/2 \rfloor \to \infty$, so no uniform bound depending on $h$ alone holds across rectangular boxes of unrestricted aspect ratio.
\item \emph{(All-cube universal extremum.)} On a cube $V_{L,L,L}$ of any side $L \ge 2$, every point $x$ of any $H$-set with $|Hx| = 3^h$ admits an edge $K$-support $T \subseteq E$ satisfying
\begin{equation}\label{eq:universal-cube}
  |T| \le a_*\lfloor a_*/2 \rfloor, \qquad a_* = \max\{h-1, 0\}.
\end{equation}
Conversely, for every $L \ge 2$ there exists a hereditarily finite object $x \in \HF(\A_b)$ over the side-$L$ cube with $|Hx| = 3^{L+1}$ and $|\TC(x)| = 3^{O(L)}$ that requires at least (and hence exactly) $L\lfloor L/2 \rfloor$ supporting atoms even when both edge and configuration atoms are permitted. Thus $\max_{L \ge 2} M_{L,L,L}(h) = a_*\lfloor a_*/2 \rfloor$ for every $h \ge 0$, and the optimal universal leading quadratic coefficient is $1/2$.
\end{enumerate}
\end{theorem}

Our third main result concerns first-order counting width and matching two-sided choiceless evaluation costs on the original unordered side-$L$ cubes $\A_b$ ($L \ge 2$, $N = |\A_b| = \Theta(L^3)$). Write $\A_0$ for $b = 0$ and $\A_{\one_o}$ for a single unit charge at any vertex $o \in V$, and write $C^m$ for first-order logic with equality and exact counting quantifiers $\exists^{=k}$ using at most $m$ distinct variable names (with formula length allowed to depend on $L$). We count distinct hereditary objects throughout a set-term evaluation. The lower bound applies even if the time and size limits are arbitrary functions of the common input size. The upper bound chooses particular limits and uses only the eight input relations.

\begin{theorem}[Counting width and matching choiceless evaluation bounds]\label{thm:width-eval}
Let $L \ge 2$ and compare the unordered side-$L$ charged cubes $\A_0$ and $\A_{\one_o}$ of Definition~\ref{def:charged-grid}.
\begin{enumerate}
\item \emph{(Counting width and tuple homogeneity.)} Whenever $6m < L^2$, both $\A_0$ and $\A_{\one_o}$---and their analytical label-and-difference expansions $\A_0^+, \A_{\one_o}^+$ of Section~\ref{subsec:local-shifts}---agree on every $C^m$ sentence. Conversely, a first-order sentence using $2L^2 + O(1)$ variable names separates the unexpanded structures $\A_0$ and $\A_{\one_o}$, so the separating counting width is $\Theta(L^2)$. Within either expansion $\A_b^+$, there is an absolute constant $C_0$ such that equality of $C^{\lceil C_0(r+1)\rceil}$ types of two $r$-tuples of atoms implies that a single circulation $k \in K$ carries one tuple to the other.
\item \emph{(Both-input evaluation lower bounds under arbitrary finite cutoffs.)} Fix any sentence of ordinary choiceless set syntax with counting (Definition~\ref{def:choiceless-semantics}), and assign each iteration occurrence arbitrary finite nonnegative clock $P$ and strict-descendant cutoff $Q$ depending only on the occurrence and the input size $N$. There exists a constant $c > 0$ depending on the syntax such that, at every sufficiently large side $L$ where the sentence distinguishes $\A_0$ from $\A_{\one_o}$, \emph{on each of the two inputs separately}:
\begin{itemize}
\item some object in the membership-closed full evaluation trace has $H$-orbit of size at least $3^{cL}$ (in particular, the full trace has size at least $3^{cL}$);
\item some admitted iteration state passed to a step evaluation has at least $3^{cL}$ distinct strict descendants.
\end{itemize}
\item \emph{(Matching upper bound on the unordered cubes.)} Conversely, there exist one fixed sentence of the same choiceless set syntax and constants $C_1, C_2 > 0$ such that, with polynomial clocks $O(N^2)$ and strict-descendant cutoffs $\lfloor 3^{C_1 N^{1/3}} \rfloor$, the sentence decides $\sum_{v \in V} b_v = 0$ in $\F$ on every side-$L$ charged cube $\A_b$ ($L \ge 2$, $b \in \F^V$) using a full evaluation trace of at most $3^{C_2 L}$ distinct objects.
\end{enumerate}
\end{theorem}

Our fourth main result transfers the quantitative both-input lower bounds directly---without encoding a set simulator inside the logic---to topological and combinatorial promise problems on bounded-degree flag simplicial two-complexes and locally surjective bipartite graph maps. Recall that the \emph{flag} (or \emph{clique}) complex of a simple graph $G$ is the simplicial complex whose simplices are the nonempty cliques of $G$.

\begin{theorem}[Bounded-degree flag two-complexes and graph sections]\label{thm:flag}
Fix ordinary choiceless set syntax with counting and arbitrary occurrence- and size-dependent finite nonnegative cutoffs $(P, Q)$ as in Theorem~\ref{thm:width-eval}(2).
\begin{enumerate}
\item \emph{(Elementary abelian fundamental groups.)} There exist an absolute constant $D$ and, for each $L \ge 2$, equal-size pairs of unordered simple graphs $(G_{L,0}, G_{L,\one_o})$ on $n = \Theta(L^6)$ vertices of maximum degree at most $D$ whose flag complexes $K_{L,0}, K_{L,\one_o}$ are connected, two-dimensional, and have elementary abelian $3$-group fundamental groups $\pi_1(K_{L,b}) \cong \F^{r_b}$ with $r_0 - r_{\one_o} = 1$, together with induced marked six-cycles (given by six unary singleton predicates in cyclic order) that are essential of order three in $K_{L,0}$ and nullhomotopic in $K_{L,\one_o}$. For any fixed syntax separating either the unmarked pairs (testing whether $|\pi_1|$ is a square) or the marked pairs (testing nullhomotopy of the marked six-cycle), there is $c > 0$ depending on the syntax such that at every sufficiently large separating size, \emph{on each input}, some trace object has induced $H$-orbit at least $3^{cn^{1/6}}$ and some admitted state has at least $3^{cn^{1/6}}$ strict descendants. Both promised problems are decidable in ordinary polynomial time, and any connected finite two-complex with fundamental group $\F^r$ requires at least $\binom{r}{2}$ two-cells.
\item \emph{(Mod-three first homology.)} Without the abelian-$\pi_1$ promise, there exist equal-size pairs of unordered simple graphs of maximum degree at most $D'$ on $n = \Theta(L^3)$ vertices with connected two-dimensional flag complexes for which deciding parity of $\dim_{\F} H_1(-;\F)$ on unmarked pairs, or vanishing of a marked induced six-cycle in $H_1(-;\F)$ on marked pairs, forces both lower bounds of order $3^{\Omega(n^{1/3})}$ on each input at every sufficiently large separating size.
\item \emph{(Strict versus homotopy graph sections.)} There exist equal-size pairs of two-sorted unordered structures on $n = \Theta(L^3)$ atoms encoding locally surjective homomorphisms $p : J \to B$ between connected bipartite simple graphs of bounded degree whose one-dimensional geometric realizations admit a continuous homotopy section $s : |B| \to |J|$ ($p \circ s \simeq \mathrm{id}_{|B|}$), such that deciding existence (or odd parity of the count) of a strict graph section forces both lower bounds of order $3^{\Omega(n^{1/3})}$ on each input at every sufficiently large separating size.
\end{enumerate}
\end{theorem}

\subsection*{Relationship to prior work}
The choiceless set formalism originates in Blass, Gurevich, and Shelah~\cite[Sections~4--5]{bgs1999}; we follow the set-term presentation of Lichter and Schweitzer~\cite[Section~2]{ls2024} as specialized in~\cite[Sections~2.1 and~9.1]{openaiWSC2026}. Hierarchical equivalence-class compression of partial parity sums on unordered inputs goes back to Dawar, Richerby, and Rossman~\cite[Section~5]{drr2008} and Pakusa, Schalth\"ofer, and Selman~\cite[pp.~19:7--19:8]{pss2016} on Cai--F\"urer--Immerman graphs. Peng and Wu~\cite[Lemma~3.1, Theorem~2 and Section~10]{pw2026} compare different cuts by refining sums of abelian torsors on product CFI structures. Our two-sweep algorithm in Section~\ref{sec:sweep} handles the nonabelian face-label corrections in~\eqref{eq:delta} where scalar sums carry no observable origin and joins two cuts compressed under incompatible open-face sets.

The OpenAI preprints~\cite{openaiCPT2026,openaiWSC2026} introduced the ternary box group $H$, the charged structures $\A_b$, the linear solvability query, and the recovery of coordinate frames and face labels~\cite[Sections~1--5]{openaiCPT2026}, \cite[Sections~3 and~5--9]{openaiWSC2026}. Their support bound~\cite[Proposition~8]{openaiCPT2026}, \cite[Proposition~6.3]{openaiWSC2026} is $2L(q\log_3 N)^2 = 2Lh^2$ for orbits of size $3^h = N^q$, obtained by choosing up to $2La$ edges for each of $d \le h$ basis functionals in $K_0^\perp$. Sheshadri~\cite[Lemma~4.4, Equation~(5.2), Lemma~5.2, Section~10.3, and Appendix~A]{sheshadri2026} used relative dual boxes, direct recursive local shifts on hereditarily finite sets, arbitrary finite clocks, and common supports of sizes $3t(t+1)^3$ (for $t < L$) and $Lt$ in a study of stronger logics with witnessed choice and rank operators. Liston~\cite[pp.~19--20 and~53--55]{liston2026} averaged sparse fillings on a cubical torus. For continuous fillings by coordinate projection see Guth~\cite[Section~7.4, Steps~1--2, and Proposition~8.1.2]{guth2005}.

The research note~\cite[Theorems~1.2 and~5.6, Lemma~6.2, Sections~7--9]{anthropic2026} already proves an exponential lower bound on each input of related linear systems. It bounds the union of moving faces by twice the orbit logarithm, and its comparison of program runs needs a resource bound on only one side. Sheshadri~\cite[Section~10.3 and Theorem~A.1]{sheshadri2026} also treats arbitrary clocks and hereditary state costs on different structures, even with witnessed choice. Werby~\cite[Section~1 and Lemma~5.1]{werby2026} transfers nondefinability through constraint interpretations and explicitly leaves the quantitative bound behind.

Here the common filling problem has an exact answer through the first crossing, with no restriction on the nonzero abelian coefficient group. Joint isotropy gives the sharp universal cube estimate and an example of small hereditary size attaining it. For the ternary grids we obtain a linear variable bound for tuple homogeneity and use direct transport to bound both a single orbit and an admitted state under the set-term semantics below. The double sweep matches the exponential order for that same input vocabulary. Finally we realize the local comparison directly on flag complexes and graph maps. The cup-product argument recalls a classical restriction on the size of such presentations. No external separation result is needed, and no claim about general topological decision problems or low-dimensional topology conjectures is intended.

\section{Methodology}\label{sec:methodology}

The private project record attributes the problem selection, research direction and verification requirements to Fereydoun Memarzanjany. The following account distinguishes the tools used in the mathematical work and the preparation of this version.

\begin{itemize}
\item \textbf{OpenAI GPT-6.3 Astra (Ultra and Max sessions):} formulated the scalar-extension isotropy bound on the full central annihilator (Lemma~\ref{lem:union}), the averaged double-slice cube estimate (Lemma~\ref{lem:cube-slice}), and the sharp rectangular common-filling and first-crossing proof (Theorem~\ref{thm:first-crossing}). These sessions developed the recursive box-separator $K$-homogeneity argument (Proposition~\ref{prop:hom}), the explicit inverse for direct set transport and the one-sided trace induction with clock-independent stabilizer descent (Lemma~\ref{lem:transport} and Proposition~\ref{prop:cost}), the two-sweep $3^{O(L)}$ evaluation algorithm on the eight relations and low-descendant sharp witness (Section~\ref{sec:sweep}), and the homogenized rank formula, product flag two-complex, and bipartite graph-section constructions (Section~\ref{sec:flag}). They wrote the five finite-control Python scripts covering dual strips, local shift cosets, matrix nullities, sweep compression, and exhaustive primal $\F$ support searches across $242{,}691$ face sets and $1{,}001$ extremal circuit patches.
\item \textbf{Google Gemini 4 Carbon (high reasoning effort):} combined the precursor proofs and the rectangular filling argument, drafted the unified manuscript, prepared the TikZ illustration from the earlier construction, reviewed arguments and references, consolidated the Python tests in \texttt{verify\_h25.py}, and prepared the initial statement inventory.
\item \textbf{OpenAI GPT-6.3 Astra (Max), separate review session.} Checked the unified draft, sources and tests, added controls and revised the integer bounds, evaluation, sweep and attachment arguments, small-grid cases, citations and test descriptions.
\item \textbf{OpenAI GPT-6.3 Astra (Max), independent recheck session.} Reconstructed the revised proofs, checked sources and tested transport and cut joins. This session added the comparison with Peng and Wu and corrected the scope of Remark~\ref{rem:scope-wsc}.
\end{itemize}

\subsection*{Verification boundaries and data access}
The proofs are mathematical. The computations in Section~\ref{sec:verification} are finite regression tests. No Lean proof of Theorems~\ref{thm:first-crossing}--\ref{thm:flag} is supplied. We inspected the Lean~4 sources accompanying~\cite{openaiCPT2026,openaiWSC2026} at the commit in the references, without replay. In \texttt{WitnessedChoice/Model.lean}, lines~454--490 and~543--594 give the strict descendants, guard on the current state, fuel $p+1$, and nonnegative floor of a real-polynomial budget. Our set syntax permits this numerical convention and independent finite bounds at each iteration. This does not identify it with the store-based program model in \texttt{Choiceless/Model.lean}, lines~543--561, which imposes separate polynomial time and global space bounds.

In \texttt{WitnessedChoice}, \texttt{GridAction.lean} lines~115--119 and~177--183 give side-dependent support bounds. \texttt{FormTransfer.lean} lines~580--621 use a nonlinear homogeneity hypothesis. The declaration at \texttt{TermGraphs.lean} lines~956--959 gives an agreeing side for each sentence, whereas the paper argument in~\cite[Section~9]{openaiWSC2026} gives eventual agreement under polynomial budgets. The first two scope paragraphs of the upstream \texttt{lean/docs/243.md} disagree on witnessed-choice coverage, so our comparisons refer to the declarations themselves.

Remark~\ref{rem:scope-wsc} separates a conditional witnessed-choice observation from the results proved here. The scripts and output logs are available in the private review materials, outside the manuscript archive. No public data deposit is asserted.

\section{Rectangular boxes, common fillings, and central supports}\label{sec:support}

\subsection{Primal cochains and relative cubical duality}\label{subsec:duality}
Fix integers $2 \le s \le m \le n$ and permute coordinates so that the primal box has vertex set
\[
  V = V_{m,s,n} = \{0,\dots,m-1\} \times \{0,\dots,s-1\} \times \{0,\dots,n-1\}
\]
along axes $1, 2, 3$ (written $x, y, z$, with vertex counts $L_1 = m$, $L_2 = s$, $L_3 = n$). Let $E$ be the set of positively directed unit grid edges $e = (v, i)$ from $v$ to $v + e_i$ ($i \in \{1,2,3\}$, $v_i \le L_i - 2$), and write $\epsilon_{ve} \in \{0, \pm 1\}$ for the incidence matrix entry ($+1$ at the head $v + e_i$, $-1$ at the tail $v$, and $0$ otherwise), with boundary operator $\partial : G^E \to G^V$, $(\partial q)_v = \sum_{e \in E} \epsilon_{ve} q_e$, over any abelian group $G$. Let $F$ be the set of elementary unit squares $f = (v, i, j)$ ($1 \le i < j \le 3$, $v_i \le L_i - 2$, $v_j \le L_j - 2$), oriented by traversing $+e_i, +e_j, -e_i, -e_j$ from the lower corner $v$, and write $c^f \in \ZZ^E$ for the resulting signed edge indicator ($\partial c^f = 0$). For an edge cochain $\ell \in G^E$, its curl $D\ell \in G^F$ is
\[
  (D\ell)(v,i,j) = \ell(v,i) + \ell(v+e_i, j) - \ell(v+e_j, i) - \ell(v,j) = \Delta_i \ell_j(v) - \Delta_j \ell_i(v),
\]
where $\Delta_i$ is the forward difference along axis $i$. A \emph{gradient} is a coboundary $\partial^{\mathsf{T}} u \in G^E$, $(\partial^{\mathsf{T}} u)(v,i) = u(v+e_i) - u(v)$ for $u \in G^V$. Every gradient satisfies $D(\partial^{\mathsf{T}} u) = 0$. Conversely, if $\eta \in G^E$ satisfies $D\eta = 0$, define $u(v) \in G$ by summing $\eta$ along any coordinate-monotone path from $(0,0,0)$ to $v$: any two monotone paths to $v$ differ by adjacent transpositions replacing $+e_i, +e_j$ with $+e_j, +e_i$ across unit squares, each changing the sum by $\pm(D\eta)(f) = 0$, so $u$ is well defined and $\partial^{\mathsf{T}} u = \eta$. Thus two cochains in $G^E$ differ by a gradient if and only if they have the same curl.

Following the relative dual-box setup of~\cite[Lemma~4.4]{sheshadri2026}, consider the integral cubical complex $\mathcal{Q} = [0,m]\times[0,s]\times[0,n]$ relative to its entire topological boundary $\mathcal{B} = \partial\mathcal{Q}$. Associating each primal vertex coordinate $v_r \in \{0,\dots,L_r-1\}$ to the unit dual interval $[v_r, v_r+1]$ and each primal step $[v_r, v_r+1]$ ($0 \le v_r \le L_r-2$) to the interior coordinate $v_r + 1 \in \{1,\dots,L_r-1\}$ gives bijections $e \mapsto \check{e}$ from primal edges $E$ onto nonboundary dual unit squares and $f \mapsto \check{f}$ from primal faces $F$ onto nonboundary dual unit edges. Orient every dual cell by increasing free coordinate axes, using the standard cubical boundary $\partial(I_a \times I_b) = (\partial I_a)\times I_b - I_a \times (\partial I_b)$ for $a < b$. Weighting $\check{e}$ for $e = (v,i)$ by $(-1)^{i-1}\ell(e)$ defines an isomorphism of abelian groups $\Upsilon : G^E \xrightarrow{\sim} C_2(\mathcal{Q},\mathcal{B}; G)$,
\[
  \Upsilon(\ell) = \sum_{i=1}^3 \sum_{e=(v,i)\in E} (-1)^{i-1}\ell(e)\,\check{e}.
\]
Direct expansion in each of the three complementary directions $k \in \{1,2,3\}$ ($\{i,j,k\} = \{1,2,3\}$, $i < j$) shows that on the dual edge $\check{f}$ of $f = (v,i,j)$ (which is parallel to axis $k$), the relative boundary $\partial^{\mathrm{rel}}\Upsilon(\ell) \in C_1(\mathcal{Q},\mathcal{B}; G)$ has coefficient $(-1)^{k-1}(D\ell)(f)$, while boundary facets in $\mathcal{B}$ vanish modulo $\mathcal{B}$. Hence $\partial^{\mathrm{rel}}\Upsilon(\ell)$ is a relative $1$-cycle supported on $\{\check{f} : f \in \supp(D\ell)\}$, and any relative $2$-chain $\Psi \in C_2(\mathcal{Q},\mathcal{B}; G)$ satisfying $\partial^{\mathrm{rel}}\Psi = \partial^{\mathrm{rel}}\Upsilon(\ell)$ corresponds via $\ell' = \Upsilon^{-1}(\Psi)$ to a cochain supported on the matching primal edges with $D\ell' = D\ell$, hence representing $\ell$ modulo gradients.

\subsection{Proof of the first-crossing support theorem}\label{subsec:first-crossing-proof}

\begin{table}[t]
\caption{Exact worst-case simultaneous support sizes $C_{m,s,n}(t)$ of Theorem~\ref{thm:first-crossing} for $1 \le t \le \min(s,6)$. Dashes denote values $t > s$ past the first crossing.}\label{tab:crossing-values}
\centering
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Box sides $(s,m,n)$ & $C(1)$ & $C(2)$ & $C(3)$ & $C(4)$ & $C(5)$ & $C(6)$ \\
\midrule
$2 \times 2 \times 2$ & $0$ & $2$ & --- & --- & --- & --- \\
$2 \times 4 \times 4$ & $0$ & $4$ & --- & --- & --- & --- \\
$5 \times 5 \times 5$ & $0$ & $1$ & $2$ & $4$ & $10$ & --- \\
$6 \times 6 \times 6$ & $0$ & $1$ & $2$ & $4$ & $6$ & $18$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.82]
  \draw[gray!45,thin] (0,0) grid (3,3);
  \draw[ink,very thick] (0,0) rectangle (3,3);
  \draw[ink,very thick] (1,1) rectangle (2,2);
  \foreach \i in {0,1,2,3} {
    \foreach \j in {0,1,2,3} {
      \fill[ink] (\i,\j) circle (1.6pt);
    }
  }
  \foreach \i in {0,1} {
    \draw[warm,line width=3.0pt] (\i,1.08) -- (\i,1.92);
  }
  \node[font=\small] at (1.5,-0.42) {$x$};
  \node[font=\small] at (-0.42,1.5) {$z$};
\end{tikzpicture}
\caption{A single constant-$y$ slice of the sharpness construction in Theorem~\ref{thm:first-crossing} for $p = 2$: marked $z$-edges (thick) at $z = p-1 = 1$, $0 \le x < p$, and the $p = 2$ concentric vertex-disjoint detecting circuits $\partial([p-1-j, p+j]^2)$ ($j = 0, 1$), each traversing exactly one marked edge.}\label{fig:disjoint-circuits}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:first-crossing}]
Let $A \subseteq F$ have size $|A| = t$ and let $\check{A} = \{\check{f} : f \in A\}$ be the corresponding set of nonboundary dual unit edges in $\mathcal{Q} = [0,m]\times[0,s]\times[0,n]$. Partition $\check{A}$ into connected components $C_1,\dots,C_r$ in the $1$-skeleton of $\mathcal{Q}$ \emph{before} collapsing $\mathcal{B}$. For any relative $1$-cycle $\gamma = \sum_{e \in \check{A}} \gamma_e e$ ($\partial\gamma \in C_0(\mathcal{B}; G)$), every vertex $w \in V(C_\alpha) \setminus \mathcal{B}$ has all its $\check{A}$-incident edges inside $C_\alpha$, so $(\partial(\gamma|_{C_\alpha}))_w = (\partial\gamma)_w = 0$. Hence each restriction $\gamma|_{C_\alpha}$ is itself a relative $1$-cycle. For a single component $C$ with $k_i$ edges parallel to axis $i$ ($i \in \{1,2,3\}$) and $k = k_1 + k_2 + k_3$, the coordinate span of $V(C)$ along axis $i$ is at most $k_i$.

\emph{Step 1: Components not meeting two opposite walls.}
Suppose first that $C$ meets at least one wall of $\mathcal{B}$ but never meets both $\{x_j = 0\}$ and $\{x_j = L_j\}$ for any $j \in \{1,2,3\}$. Choose one wall met by $C$, say $\{x_i = 0\}$ after reflecting axis $i$ if it is $\{x_i = L_i\}$. Because $C$ is connected, meets $\{x_i = 0\}$, and misses $\{x_i = L_i\}$, every vertex $u \in V(C)$ satisfies $0 \le u_i \le \min(k_i, L_i - 1)$. Project $C$ orthogonally onto $\{x_i = 0\}$ via $\pi_i(u) = u - u_i e_i$, and let $P_i(u)$ be the directed axis-$i$ edge chain of length $u_i$ from $\pi_i(u)$ to $u$, so $\partial P_i(u) = u - \pi_i(u)$. If $u \in V(C) \cap \mathcal{B}$, then since $u_i < L_i$, either $u_i = 0$ (so $P_i(u) = 0$) or $u_j \in \{0, L_j\}$ for some $j \ne i$, in which case $P_i(u)$ lies wholly within the transverse wall $\{x_j = u_j\} \subseteq \mathcal{B}$. For each dual edge $e \in C$ from $u$ to $v = u + e_r$: if $r = i$, set the strip $S_i(e) = 0$ and $\pi_i(e) = 0$, noting $e - (P_i(v) - P_i(u)) = 0$; if $r \ne i$, let $S_i(e)$ be the signed strip of $u_i \le k_i$ unit squares spanning $[0, u_i]$ in coordinate $i$ across $e$, oriented so that $\partial S_i(e) = e - \pi_i(e) - (P_i(v) - P_i(u))$. Because $e \notin \mathcal{B}$ is parallel to $r \ne i$, its third coordinate lies in $\{1,\dots,L_q-1\}$, so every unit square in $S_i(e)$ is a nonboundary dual square. Summing over $e \in C$ with coefficients $\gamma_e$ yields
\[
  \partial\Bigl(\sum_{e \in C} \gamma_e S_i(e)\Bigr)
  = \gamma|_C - \sum_{e \in C, r(e)\ne i} \gamma_e \pi_i(e) - \sum_{w \in V(C)} (\partial(\gamma|_C))_w P_i(w).
\]
Every $\pi_i(e)$ lies in $\{x_i = 0\} \subseteq \mathcal{B}$; $(\partial(\gamma|_C))_w = 0$ for $w \notin \mathcal{B}$; and $P_i(w) \subseteq \mathcal{B}$ for $w \in V(C) \cap \mathcal{B}$. Thus $\partial^{\mathrm{rel}}(\sum_{e \in C}\gamma_e S_i(e)) = \gamma|_C$. The union of strips over the $k - k_i$ edges of $C$ transverse to axis $i$ depends only on $C$ and uses at most $k_i(k - k_i) \le \lfloor k^2/4 \rfloor$ nonboundary dual squares.

Suppose next that $C$ is wholly interior ($V(C) \cap \mathcal{B} = \emptyset$). Then $\partial(\gamma|_C) = 0$ absolutely, and the bounding box $\prod_{i=1}^3 [x_i^-, x_i^+]$ of $V(C)$ satisfies $1 \le x_i^- \le x_i^+ \le L_i - 1$ and $x_i^+ - x_i^- \le k_i$ for each $i$. Project successively along axes $1, 2, 3$ to an extreme corner $(a_1, a_2, a_3) \in \prod_{i=1}^3 \{x_i^-, x_i^+\}$ chosen uniformly at random (compare the continuous rectangle projections in~\cite[Section~7.4, Step~2]{guth2005}). At each stage the incoming $1$-chain is an absolute $1$-cycle, so all endpoint paths cancel; every swept square lies inside $\prod_{i=1}^3 [1, L_i-1]$ and is therefore nonboundary; an original edge in direction $j$ collapses to a point at stage $j$ and sweeps nothing thereafter; and at stage $i \in \{1,2\}$ each surviving transverse edge sweeps $|u_i - a_i|$ squares, with mean $\tfrac{1}{2}(x_i^+ - x_i^-) \le \tfrac{1}{2}k_i$. By linearity of expectation, the expected number of squares swept (even counted with multiplicity) is at most
\[
  \frac{1}{2}k_1(k_2 + k_3) + \frac{1}{2}k_2 k_3 = \frac{1}{2}\sum_{1 \le i < j \le 3} k_i k_j \le \frac{k^2}{6} \le \frac{k^2}{4}.
\]
Fixing an outcome $(a_1,a_2)$ at or below the mean gives a common support of size at most $\lfloor k^2/6 \rfloor \le \lfloor k^2/4 \rfloor$ for all cycles on $C$. Summing $\lfloor (k^{(\alpha)})^2/4 \rfloor$ across components when no component meets opposite walls gives $\sum_\alpha \lfloor (k^{(\alpha)})^2/4 \rfloor \le \lfloor (\sum_\alpha k^{(\alpha)})^2/4 \rfloor = \lfloor t^2/4 \rfloor$. Since $k^{(\alpha)} \le t < s \le L_i$ whenever $0 \le t < s$, no component can cross at $t < s$, proving $C_{m,s,n}(t) \le \lfloor t^2/4 \rfloor$ for $0 \le t < s$.

\emph{Step 2: First crossing at $t = s$.}
Assume $t = s$. If no component of $\check{A}$ meets opposite walls, Step~1 gives $c_G(A) \le \lfloor s^2/4 \rfloor < s\lfloor m/2 \rfloor$ (valid for all $2 \le s \le m$). If some component crosses between $\{x_i = 0\}$ and $\{x_i = L_i\}$, it needs at least $L_i \ge s = t$ edges, so $L_i = s$ and all $s$ edges of $\check{A}$ form a single straight dual line along an axis of length $s$. Removing one copy of $s$ from the sorted multiset $\{s, m, n\}$ always leaves $\{m, n\}$, so after permuting any tied axes of length $s$ the crossing segment is $\{u\} \times [0,s] \times \{v\}$ with $1 \le u \le m-1$ and $1 \le v \le n-1$. Put $\delta = \min(u, m-u, v, n-v) \le \lfloor m/2 \rfloor$. Because the $s-1$ interior vertices $(u,1,v),\dots,(u,s-1,v)$ lie outside $\mathcal{B}$ and have degree two in $\check{A}$, every relative $1$-cycle on $\check{A}$ assigns a constant coefficient $g \in G$ to all $s$ edges. Sliding the segment straight to the nearest parallel wall among $\{x = 0\}, \{x = m\}, \{z = 0\}, \{z = n\}$ keeps its two endpoints inside $\{y = 0\} \cup \{y = s\} \subseteq \mathcal{B}$ and fills every such cycle using the same $s\delta$ nonboundary dual squares. Thus $c_G(A) \le s\delta \le s\lfloor m/2 \rfloor$, and Table~\ref{tab:crossing-values} illustrates the jump at $t = s$.

\emph{Step 3: Sharpness by vertex-disjoint circuits.}
Fix $g \ne 0$ in $G$. For $t \in \{0,1\}$, $\lfloor t^2/4 \rfloor = 0$ makes the lower bound trivial. For $2 \le t < s$, put $p = \lfloor t/2 \rfloor \ge 1$ and $q = t - p \ge 1$, noting $2p \le t < s \le \min(m,n)$ and $q < s$. Define $\ell \in G^E$ by placing $g$ on the $z$-edges $((x,y,p-1), 3)$ for $0 \le x < p$ and $0 \le y < q$, and $0$ elsewhere. Because the patch starts at the outer boundaries $x = 0$ and $y = 0$, nonzero curls occur only along its upper internal borders: $q$ faces $((p-1, y, p-1), 1, 3)$ ($0 \le y < q$) and $p$ faces $((x, q-1, p-1), 2, 3)$ ($0 \le x < p$), each with curl $-g$, giving $|\supp(D\ell)| = q + p = t$. In each layer $0 \le y < q$ and for each $0 \le j < p$, consider the oriented square circuit $R_{y,j} = \partial([p-1-j, p+j] \times \{y\} \times [p-1-j, p+j])$ in the $xz$-plane (Figure~\ref{fig:disjoint-circuits}). Its vertex coordinates lie in $[0, 2p-1] \subseteq [0, \min(m,n)-1]$. Because $p-1-j \le p-1 < p \le p+j$, $R_{y,j}$ meets $\supp(\ell)$ in the single $z$-edge at $x = p-1-j, z = p-1$, so its signed circulation is $\pm g \ne 0$. Adding a gradient leaves every circuit sum unchanged, so every representative of $\ell$ modulo gradients is nonzero on at least one edge of each $R_{y,j}$. Distinct $(y,j)$ yield pairwise vertex-disjoint circuits (disjoint $y$-planes, and concentric $L^\infty$-spheres around $(p-\tfrac{1}{2}, p-\tfrac{1}{2})$ within each $y$-plane), forcing $c_G(\supp(D\ell)) \ge pq = \lfloor t^2/4 \rfloor$.

Finally, for any straight crossing line at $(u,v) \in \{1,\dots,m-1\}\times\{1,\dots,n-1\}$ when $t = s$, place $g$ on the $s u$ edges $((x, y, v-1), 3)$ for $0 \le x < u$ and $0 \le y < s$, and $0$ elsewhere. Its curl is $-g$ on the $s$ faces $((u-1, y, v-1), 1, 3)$ ($0 \le y < s$) and $0$ elsewhere. For $0 \le y < s$ and $0 \le j < \delta = \min(u, m-u, v, n-v)$, the $s\delta$ oriented rectangle boundaries $\partial([u-1-j, u+j] \times \{y\} \times [v-1-j, v+j])$ lie inside $V_{m,s,n}$, are pairwise vertex-disjoint, and each carry circulation $\pm g \ne 0$, proving $c_G(A) \ge s\delta$. Choosing $(u,v) = (\lfloor m/2 \rfloor, \lfloor m/2 \rfloor)$ gives $\delta = \lfloor m/2 \rfloor$ and $C_{m,s,n}(s) = s\lfloor m/2 \rfloor$.
\end{proof}

\subsection{The ternary charged-box structures and active-face bound}\label{subsec:grid-group}
Specialize now to the prime field $\F$ on $V = V_{m,s,n}$, with $\tfrac{1}{2} = 2$ in $\F$. Set
\[
  K = \ker(\partial : \F^E \to \F^V), \qquad P = (\F^2)^F, \qquad \omega\bigl((r_1,s_1),(r_2,s_2)\bigr) = r_1 s_2 - s_1 r_2.
\]
Following~\cite[Section~3.1]{openaiCPT2026} and~\cite[Section~3.3]{openaiWSC2026}, equip $H = P \times K$ with the multiplication
\begin{equation}\label{eq:group-law}
  (a, k)(a', k') = \Bigl(a + a',\; k + k' + \tfrac{1}{2}\sum_{f \in F} \omega(a_f, a'_f)\, c^f\Bigr).
\end{equation}
Since $\partial c^f = 0$ and $\omega$ is alternating and bilinear, $H$ is a group with identity $(0,0)$, inverse $(a,k)^{-1} = (-a,-k)$, center containing $\{0\}\times K$, and commutator $[(a,k),(a',k')] = (0, \sum_{f \in F} \omega(a_f, a'_f)c^f)$. Write $F(e)$ and $F(v)$ for the sets of squares incident to $e \in E$ and $v \in V$.

\begin{definition}[Charged-grid relational structures]\label{def:charged-grid}
Fix $b \in \F^V$. For each $e \in E$, the \emph{edge block} $Y_e$ consists of all triples $(e, u, z)$ with $u \in (\F^2)^{F(e)}$ and $z \in \F$. For each $v \in V$, the \emph{configuration block} $X_v$ consists of all selections $y = (y_e)_{e \in \starv(v)} \in \prod_{e \in \starv(v)} Y_e$ such that the two edges of every face $f \in F(v)$ meeting at $v$ carry the same vector $u_f \in \F^2$ and $\sum_{e \in \starv(v)} \epsilon_{ve} z(y_e) = b_v$. The finite relational structure $\A_b$ has universe $\bigsqcup_{e \in E} Y_e \sqcup \bigsqcup_{v \in V} X_v$ and eight binary relations:
\begin{itemize}
\item the two sort diagonals $\Ed = \{(y,y) : y \in \bigsqcup_e Y_e\}$ and $\Cf = \{(\alpha,\alpha) : \alpha \in \bigsqcup_v X_v\}$;
\item the two same-block equivalences $\EB = \bigsqcup_e (Y_e \times Y_e)$ and $\VB = \bigsqcup_v (X_v \times X_v)$;
\item directed incidence $\Inc = \{(\alpha, y_e(\alpha)) : v \in V,\ \alpha \in X_v,\ e \in \starv(v)\}$;
\item the three corrected difference relations $\Zrel_\delta$ ($\delta \in \F$), holding on $((e,u,z),(e',u',z'))$ if and only if $e = e'$ and
\begin{equation}\label{eq:delta}
  \delta = z' - z - \tfrac{1}{2}\sum_{f \in F(e)} c^f_e\, \omega(u_f, u'_f).
\end{equation}
\end{itemize}
\end{definition}

Because $\deg(v) \ge 3$, the divergence equation removes exactly one scalar degree of freedom at every $v \in V$ independently of $b_v$, so $|Y_e| = 3^{2|F(e)|+1} \le 3^9$ and $|X_v| = 3^{2|F(v)|+\deg(v)-1} \le 3^{29}$; on a cube $V_{L,L,L}$, $N = |\A_b| = \Theta(L^3)$ depends only on $L$. Each $(a,k) \in H$ acts on $Y_e$ by
\begin{equation}\label{eq:edge-action}
  (a,k)\cdot(e,u,z) = \Bigl(e,\; (u_f + a_f)_{f \in F(e)},\; z + k_e + \tfrac{1}{2}\sum_{f \in F(e)} c^f_e\, \omega(a_f, u_f)\Bigr)
\end{equation}
and componentwise on $X_v$. For $\alpha \in X_v$, summing~\eqref{eq:edge-action} against $\epsilon_{ve}$ cancels each face term across the two edges of $f \in F(v)$ at $v$ (whose signs $\epsilon_{ve} c^f_e$ are opposite) and adds $(\partial k)_v = 0$, preserving $X_v$; left-quotient invariance of~\eqref{eq:group-law} preserves $\Zrel_\delta$. Testing the zero states $(e,0,0)$ recovers $a$ and $k$, so $H$ acts faithfully on $\bigsqcup_{e \in E} Y_e$ and extends recursively to $\HF(\A_b)$. Under $\{0\}\times K$, an atom in $Y_e$ detects $k_e$, and an atom in $X_v$ detects $k|_{\starv(v)}$.

Now let $X$ be any $H$-set, fix $x \in X$ with stabilizer $S = \Stab_H(x)$ and orbit size $|Hx| = [H:S] = 3^h$, let $U \le P$ be the image of $S$ under the group homomorphism $\pi_P : H \to P$, $(a,k) \mapsto a$, and put $K_0 = \{k \in K : (0,k) \in S\}$. Because $P$ and $K$ are $\F$-vector spaces, $U$ and $K_0$ are subspaces, $|S| = |U|\cdot|K_0|$, and
\[
  a = \codim_P U, \qquad d = \codim_K K_0, \qquad a + d = h.
\]
Let $W = K_0^\perp = \{\lambda \in K^* : \lambda|_{K_0} = 0\}$ ($\dim_{\F} W = d$), and form the active-face union
\[
  A = \{f \in F : \exists \lambda \in W,\ \lambda(c^f) \ne 0\}, \qquad t = |A|.
\]

\begin{lemma}[Active-face union bound]\label{lem:union}
One has $t \le a$.
\end{lemma}

\begin{proof}
For $W = 0$ one has $t = 0 \le a$. Otherwise choose a basis $\lambda_1,\dots,\lambda_d$ of $W$. For any $u, u' \in U$, pick lifts $(u,k), (u',k') \in S$; their commutator $(0, \sum_{f \in F}\omega(u_f,u'_f)c^f)$ lies in $S \cap (\{0\}\times K) = \{0\}\times K_0$, so $\sum_{f \in F}\lambda_r(c^f)\omega(u_f, u'_f) = 0$ for every $1 \le r \le d$. Introduce independent indeterminates $X_1,\dots,X_d$ over $\F$, put $\mathbb{K} = \F(X_1,\dots,X_d)$, and consider the alternating $\mathbb{K}$-bilinear form
\[
  \Omega(x,y) = \sum_{f \in F}\Bigl(\sum_{r=1}^d X_r \lambda_r(c^f)\Bigr)\omega(x_f, y_f)
\]
on $P_{\mathbb{K}} = P \otimes_{\F} \mathbb{K} = (\mathbb{K}^2)^F$. The coefficient polynomial $\sum_{r=1}^d X_r \lambda_r(c^f)$ is nonzero in $\mathbb{K}$ if and only if $f \in A$. Hence the radical $R$ of $\Omega$ is $(\mathbb{K}^2)^{F\setminus A}$, the quotient $P_{\mathbb{K}}/R \cong (\mathbb{K}^2)^A$ has $\mathbb{K}$-dimension $2t$ with an induced nondegenerate alternating form $\bar{\Omega}$, and the image $\bar{U}$ of $U_{\mathbb{K}} = U \otimes_{\F} \mathbb{K}$ in $P_{\mathbb{K}}/R$ satisfies $\bar{U} \subseteq \bar{U}^\perp$. Nondegeneracy gives $\dim_{\mathbb{K}}\bar{U} + \dim_{\mathbb{K}}\bar{U}^\perp = 2t$, so $\dim_{\mathbb{K}}\bar{U} \le t$, and therefore $a = \dim_{\mathbb{K}}(P_{\mathbb{K}}/U_{\mathbb{K}}) \ge \dim_{\mathbb{K}}\bigl((P_{\mathbb{K}}/R)/\bar{U}\bigr) = 2t - \dim_{\mathbb{K}}\bar{U} \ge t$.
\end{proof}

\subsection{Averaged cube slices and central support extrema}\label{subsec:averaging-cube}
Above the crossing threshold $t > L$ on a cube $V_{L,L,L}$, we pair Theorem~\ref{thm:first-crossing} with an averaged double-slice bound improving the $2Lt$ estimate of~\cite[Lemma~7]{openaiCPT2026}.

\begin{lemma}[Averaged double-slice common filling on cubes]\label{lem:cube-slice}
Let $L \ge 2$, let $G$ be any abelian group, and let $A \subseteq F$ be any set of $t = |A|$ faces of the cube $V_{L,L,L}$. There exists an edge set $T \subseteq E$ depending only on $A$ of cardinality
\begin{equation}\label{eq:cube-slice}
  |T| \le \left\lfloor\frac{2t\lfloor L^2/4 \rfloor}{L}\right\rfloor \le \lfloor Lt/2 \rfloor
\end{equation}
such that every cochain $\ell \in G^E$ with $\supp(D\ell) \subseteq A$ admits a representative modulo gradients supported on $T$.
\end{lemma}

\begin{proof}
Choose $(p,q) \in \{0,\dots,L-1\}^2$ uniformly at random. Given $\ell \in G^E$, subtract gradients in three stages: first integrate $\ell_1$ from $0$ along axis~$1$ on every line to obtain $\ell^{(1)}$ with $\ell^{(1)}_1 = 0$; next integrate $\ell^{(1)}_2$ from $0$ along axis~$2$ on the slice $x_1 = p$ and extend the potential constantly in $x_1$ to obtain $\ell^{(2)}$ with $\ell^{(2)}_1 = 0$ and $\ell^{(2)}_2(p,\cdot,\cdot) = 0$; finally integrate $\ell^{(2)}_3$ from $0$ along axis~$3$ on the line $(p,q,\cdot)$ and extend constantly in $(x_1,x_2)$ to obtain $r$ representing $\ell$ modulo gradients with
\[
  r_1 \equiv 0, \qquad r_2(p,y,z) = 0, \qquad r_3(p,q,z) = 0, \qquad Dr = D\ell.
\]
Then $\Delta_1 r_i = (D\ell)_{1i}$ for $i \in \{2,3\}$ everywhere, and $\Delta_2 r_3(p,y,z) = (D\ell)_{23}(p,y,z)$ on $x_1 = p$. Define $T_{p,q} \subseteq E$ from $A$ alone as follows: for each $1i$-face $((j-1,y,z), 1, i) \in A$ ($1 \le j \le L-1$, $i \in \{2,3\}$), mark the $i$-edges $((x_1,y,z), i)$ on the side of $j - \tfrac{1}{2}$ opposite $p$ ($L-j$ edges if $p \le j-1$, and $j$ edges if $p \ge j$), costing $\tfrac{j}{L}(L-j) + \tfrac{L-j}{L}j = 2j(L-j)/L$ edges in expectation; for each $23$-face $((x_1^*, j-1, z), 2, 3) \in A$, mark nothing unless $x_1^* = p$ (probability $1/L$), in which case mark the $3$-edges $((x_1, y, z), 3)$ for all $0 \le x_1 < L$ and all $y$ on the side of $j - \tfrac{1}{2}$ opposite $q$, again costing $\tfrac{1}{L}\cdot L \cdot 2j(L-j)/L = 2j(L-j)/L$ edges in expectation. Any $r_2(x_1,y,z) \ne 0$ requires an active $12$-face between $p$ and $x_1$; any $r_3(x_1,y,z) \ne 0$ either differs from $r_3(p,y,z)$ (marked by an active $13$-face) or equals $r_3(p,y,z) \ne 0$ (marked by an active $23$-face on $x_1 = p$ between $q$ and $y$). Hence $\supp(r) \subseteq T_{p,q}$ for all such $\ell$. Since $j(L-j) \le \lfloor L^2/4 \rfloor$, $\mathbb{E}[|T_{p,q}|] \le \tfrac{2\lfloor L^2/4\rfloor}{L}t$, and choosing $(p,q)$ at or below the mean gives the first bound in~\eqref{eq:cube-slice} by integrality. The second follows by monotonicity of the floor function.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:central-support}]
Let $x$ belong to an $H$-set on $V_{m,s,n}$ with $|Hx| = 3^h$. Using the notation of Lemma~\ref{lem:union}, if $d = 0$ then $K_0 = K$, so $T = \emptyset$ is an edge $K$-support of size $0$. Otherwise $d \ge 1$, so $t = |A| \le a = h - d \le h - 1 = a_*$. Every $\lambda \in W \le K^*$ extends linearly to $\F^E$, represented by an edge cochain $\ell_\lambda \in \F^E$ with $(D\ell_\lambda)(f) = \lambda(c^f)$, whence $\supp(D\ell_\lambda) \subseteq A$. Any common filling set $T \subseteq E$ for $A$ over $\F$ is an edge $K$-support of $x$: if $k \in K_T$, then for every $\lambda \in W$ with $\ell_\lambda = \ell'_\lambda + \partial^{\mathsf{T}} u_\lambda$ ($\supp(\ell'_\lambda) \subseteq T$), one has $\lambda(k) = \ell'_\lambda(k) + u_\lambda(\partial k) = 0 + 0 = 0$, so $k \in W^\perp = K_0 \le \Stab_H(x)$. Selecting one atom in $Y_e$ for each $e \in T$ gives an edge-atom $K$-support of size $|T|$.

\emph{Part~(1).} When $0 \le h \le s+1$, one has $0 \le t \le a_* \le s$. Theorem~\ref{thm:first-crossing} and monotonicity of $C_{m,s,n}$ give $|T| \le C_{m,s,n}(t) \le C_{m,s,n}(a_*)$, proving $M_{m,s,n}(h) \le C_{m,s,n}(a_*)$. For sharpness, encode a fixed enumeration of $\bigsqcup_{e \in E} Y_e$ as a nested Kuratowski ordered tuple $\tau_0 \in \HF(\A_b)$; faithfulness of $H$ on $\bigsqcup_{e \in E} Y_e$ gives $\Stab_H(\tau_0) = \{1\}$, so for any subgroup $S \le H$ the finite set $x_S = \{g\cdot\tau_0 : g \in S\} \in \HF(\A_b)$ has $\Stab_H(x_S) = S$ and $|Hx_S| = [H:S]$. Counting even just the squares parallel to the $xy$-plane gives $\dim_{\F} P = 2|F| \ge 2(m-1)(s-1)n \ge 4(s-1) > s+1$. For $h \in \{0,1,2\}$, take $S = U \times K$ for any codimension-$h$ subspace $U \le P$ to get $[H:S] = 3^h$ and support size $0 = C_{m,s,n}(a_*)$. For $3 \le h \le s+1$, put $t = h-1 \in \{2,\dots,s\}$, take the extremal cochain $\ell \in \F^E$ of Step~3 in the proof of Theorem~\ref{thm:first-crossing} ($g = 1 \in \F$, $|\supp(D\ell)| = t$, and $C_{m,s,n}(t)$ pairwise vertex-disjoint circuits $R_\alpha$ with $\ell(c(R_\alpha)) = \pm 1$), put $\lambda = \ell|_K \in K^*$, and let $U \le P$ choose a one-dimensional line in $\F^2$ on each $f \in \supp(D\ell)$ and all of $\F^2$ on $f \notin \supp(D\ell)$. Because $\omega$ vanishes on every one-dimensional subspace, $\lambda(\sum_{f \in F}\omega(u_f,u'_f)c^f) = \sum_{f \in \supp(D\ell)} (D\ell)(f)\omega(u_f,u'_f) = 0$ for all $u,u' \in U$, so $S = U \times \ker\lambda$ is a subgroup of $H$ of index $3^{t+1} = 3^h$. Each circulation $c(R_\alpha) \in K \setminus \ker\lambda$ moves $x_S$. An edge atom in $Y_e$ is moved by $c(R_\alpha)$ only if $e \in E(R_\alpha)$, and a configuration atom in $X_v$ is moved only if $\starv(v) \cap E(R_\alpha) \ne \emptyset$, which implies $v \in V(R_\alpha)$. Because the circuits $R_\alpha$ are pairwise vertex-disjoint, any single atom of either sort detects at most one $R_\alpha$, so every atom (or edge) $K$-support of $x_S$ has cardinality at least $C_{m,s,n}(t)$, establishing~\eqref{eq:fixed-box-orbit} and the divergence $(h-1)\lfloor m/2 \rfloor \to \infty$ at $s = h-1$, $m = n \to \infty$ for $h \ge 3$.

\emph{Part~(2).} On a cube $V_{L,L,L}$ ($L \ge 2$), if $d \ge 1$ and $t \le a_* = \max\{h-1,0\}$:
\begin{itemize}
\item if $t < L$, Theorem~\ref{thm:first-crossing} gives $|T| \le \lfloor t^2/4 \rfloor \le t\lfloor t/2 \rfloor \le a_*\lfloor a_*/2 \rfloor$;
\item if $t = L$, Theorem~\ref{thm:first-crossing} gives $|T| \le L\lfloor L/2 \rfloor = t\lfloor t/2 \rfloor \le a_*\lfloor a_*/2 \rfloor$;
\item if $t > L$ (so $L \le t-1$), Lemma~\ref{lem:cube-slice} gives $|T| \le \lfloor Lt/2 \rfloor \le \lfloor (t-1)t/2 \rfloor \le t\lfloor t/2 \rfloor \le a_*\lfloor a_*/2 \rfloor$, checking both parities $t = 2k$ ($(2k-1)k < 2k^2$) and $t = 2k+1$ ($k(2k+1) = t\lfloor t/2 \rfloor$).
\end{itemize}
This proves~\eqref{eq:universal-cube}. At $h = L+1$ ($L \ge 2$), Part~(1) on $s = m = n = L$ already gives $x_S \in \HF(\A_b)$ with $|Hx_S| = 3^{L+1}$ requiring $C_{L,L,L}(L) = L\lfloor L/2 \rfloor$ supporting atoms; Proposition~\ref{prop:low-tc-sharp} replaces $x_S$ by an object $X_S \in \HF(\A_b)$ with the same support requirement and orbit size, using a rotated and reflected extremal patch and $|\TC(X_S)| = 3^{O(L)}$. For $h \ge 3$, evaluating at $L = h-1$ attains $a_*\lfloor a_*/2 \rfloor$, while for $h \in \{0,1,2\}$ one has $a_*\lfloor a_*/2 \rfloor = 0$, attained on every cube.
\end{proof}

\section{Counting width and linear tuple homogeneity}\label{sec:width}

\subsection{Local shift cosets and counting width}\label{subsec:local-shifts}
Throughout this section let $V = V_{L,L,L}$ ($L \ge 2$). Following~\cite[Section~4.1]{openaiCPT2026}, define the \emph{analytical expansion} $\A_b^+$ of $\A_b$ by adjoining the three raw scalar difference predicates $D_\delta$ ($\delta \in \F$) on same-edge states ($D_\delta((e,u,z),(e',u',z')) \iff e = e' \text{ and } z' - z = \delta$) together with a common total preorder $\preceq$ on the universe whose equivalence classes are the scalar-free \emph{label classes}: $(e,u)$ on $Y_e$ (cardinality~$3$) and $(v, (u_f)_{f \in F(v)})$ on $X_v$ (cardinality $3^{\deg(v)-1} \ge 9$, independent of $b$). Because every label class $\ell$ has positive, $b$-independent cardinality, its strict-predecessor count $N_{\mathrm{pred}}(\ell) = \sum_{\ell' \prec \ell} |\ell'|$ increases strictly along the linear order of classes and agrees between $\A_b^+$ and $\A_{b'}^+$; hence $\psi_\ell(x) \equiv \exists^{=N_{\mathrm{pred}}(\ell)} y\,(y \prec x)$ defines class $\ell$ using one extra variable name $y$. The central subgroup $K$ acts by automorphisms of $\A_b^+$ (whereas full $H$ is used only on unexpanded structures).

\begin{lemma}[Persistent giant component and local shift cosets]\label{lem:giant-coset}
For every $T \subseteq E$ with $|T| < L^2$, the graph $(V, E\setminus T)$ has a unique connected component $G_T$ of size $|G_T| > L^3/2$, satisfying $G_R \subseteq G_T$ whenever $T \subseteq R$ and $|R| < L^2$. For $b, b' \in \F^V$ with $\Delta = b' - b$ and $\sigma = \sum_{v \in V}\Delta_v$, the restriction set
\begin{equation}\label{eq:shift-coset}
  P_T = \bigl\{q|_T : q \in \F^E,\ \partial q = \Delta - \sigma\one_w,\ w \in G_T\bigr\}
\end{equation}
is a single nonempty coset of $K|_T$ independent of $w \in G_T$, and restriction $P_R \to P_T$ is surjective whenever $T \subseteq R$ and $|R| < L^2$. In particular, if $p \in P_T$ and $r \in P_R$ satisfy $r|_T = p$, and $\tilde{r} \in P_R$ also satisfies $\tilde{r}|_T = p$, then $\tilde{r} - r = k|_R$ for some global circulation $k \in K_T$.
\end{lemma}

\begin{proof}
We use the coordinate-path estimate of~\cite[Appendix~A]{sheshadri2026}. Choose $(u,v) \in V^2$ uniformly and route from $u$ to $v$ by adjusting coordinates $1, 2, 3$ in turn. A fixed direction-$i$ edge across cut $[j-1,j]$ ($1 \le j \le L-1$) is traversed only when the other two endpoint coordinates take prescribed values (probability $1/L^2$) and $u_i, v_i$ straddle $j - \tfrac{1}{2}$ (independent probability $2j(L-j)/L^2 \le 1/2$), hence with probability at most $1/(2L^2)$. By the union bound, the path avoids $T$ with probability $\ge 1 - |T|/(2L^2) > 1/2$. Were every component of $(V, E\setminus T)$ of size at most $L^3/2$, two uniform vertices would share a component with probability $\sum_\alpha (|C_\alpha|/L^3)^2 \le \tfrac{1}{2}\sum_\alpha |C_\alpha|/L^3 = 1/2$, impossible. Uniqueness and $G_R \subseteq G_T$ follow because two subsets of $V$ each exceeding $L^3/2$ must intersect.

Since $\sum_{v \in V}(\Delta_v - \sigma(\one_w)_v) = 0$ and $(V,E)$ is connected, $\partial q = \Delta - \sigma\one_w$ has a solution $q \in \F^E$ for each $w \in G_T$, unique up to $\ker\partial = K$. Changing $w$ to $w' \in G_T$ adds $\sigma$ times a path flow inside $G_T \subseteq (V, E\setminus T)$, which vanishes on $T$, so $P_T$ is independent of $w \in G_T$ and is a single coset of $K|_T$. Choosing $w \in G_R \subseteq G_T$ shows $P_R \twoheadrightarrow P_T$. Finally, if $r, \tilde{r} \in P_R$ both extend $p \in P_T$, pick a common $w \in G_R$ and global lifts $q, \tilde{q} \in \F^E$ of $r, \tilde{r}$ with $\partial q = \partial\tilde{q} = \Delta - \sigma\one_w$; then $k = \tilde{q} - q \in \ker\partial = K$ satisfies $k|_R = \tilde{r} - r$ and $k|_T = p - p = 0$.
\end{proof}

Assign each block $Y_e$ edge footprint $T_{Y_e} = \{e\}$ and each block $X_v$ edge footprint $T_{X_v} = \starv(v)$ ($|T_{X_v}| \le 6$). For $p \in P_T$ and any block $J$ with $T_J \subseteq T$, define $f_p : J(\A_b) \to J(\A_{b'})$ by adding $p_e$ to the scalar $z_e$ on each $e \in T_J$. For $J = X_v$, $\starv(v) \subseteq T$ isolates $v$ in $(V, E\setminus T)$; since $L^3/2 \ge 4 > 1$, $v \notin G_T$, so choosing $w \in G_T$ gives $(\partial q)_v = \Delta_v = b'_v - b_v$ and $\sum_{e \in \starv(v)} \epsilon_{ve}(z_e + p_e) = b_v + \Delta_v = b'_v$. Thus $f_p$ is a bijection $J(\A_b) \xrightarrow{\sim} J(\A_{b'})$ with inverse $f_{-p}$, and a common shift on $T_{x_1} \cup T_{x_2}$ preserves and reflects equality, all eight relations of $\A_b$, and the analytical predicates $D_\delta$ and $\preceq$.

\begin{proposition}[Counting width bounds]\label{prop:width}
Whenever $6m < L^2$, the expanded structures $\A_0^+$ and $\A_{\one_o}^+$ (and hence $\A_0$ and $\A_{\one_o}$) satisfy the same $C^m$ sentences. Conversely, for every $L \ge 2$ there is a first-order sentence using $2L^2 + O(1)$ variable names that holds in $\A_0$ and fails in $\A_{\one_o}$.
\end{proposition}

\begin{proof}
For the lower bound, maintain the invariant that an assignment of at most $m$ variables is matched via a common shift $p \in P_T$ on the union $T$ of its footprints ($|T| \le 6m < L^2$). Dropping a variable restricts the shift. Given at most $m-1$ retained atoms with joint footprint $T_0$ ($|T_0| \le 6(m-1)$) and shift $p_0 \in P_{T_0}$, extend $p_0$ via Lemma~\ref{lem:giant-coset} separately for each block $J$ to $p_J \in P_{T_0 \cup T_J}$ ($|T_0 \cup T_J| \le 6m < L^2$), and assemble the global universe bijection $F = \bigsqcup_J f_{p_J|_{T_J}}$. On any retained atom $a_i \in J$, $T_J \subseteq T_0$ implies $p_J|_{T_J} = p_0|_{T_J}$, so $F(a_i) = a'_i$; for every $x \in J$, adding $(x, F(x))$ is jointly shifted by $p_J$. Structural induction on $C^m$ formulas preserves all exact quantifier counts.

For the upper bound on the unexpanded vocabulary, two configurations $\alpha, \alpha'$ lie in adjacent vertex blocks if and only if $\neg\VB(\alpha,\alpha') \land \exists y,y'\,(\Inc(\alpha,y) \land \Inc(\alpha',y') \land \EB(y,y'))$, and degree three is expressible using four temporary edge-atom variables. Exact block graph distance $\dist(\alpha,\alpha') = d$ ($0 \le d \le 3(L-1)$) is definable for fixed $L$ with a constant number of recycled walk variables by requiring a walk of length $d$ and excluding walks of lengths $< d$. Existentially quantify four configuration representatives $(c_0, c_1, c_2, c_3)$ of degree-three corner blocks such that $c_1,c_2,c_3$ are in distinct blocks at distance $L-1$ from $c_0$ (valid also at $L = 2$, where $L-1 = 1$). In any such corner frame on $V_{L,L,L}$~\cite[Lemma~5.1]{openaiWSC2026}, a vertex $v = (x_1,x_2,x_3)$ satisfies $\dist(c_0,v) - \dist(c_i,v) = 2x_i - (L-1)$ for $i = 1,2,3$, so each block $X_{(x_1,x_2,x_3)}$ is uniquely specified relative to $(c_0,c_1,c_2,c_3)$ using $O(1)$ temporary variables. Now existentially quantify one configuration $\alpha_{x_1,x_2,x_3} \in X_{(x_1,x_2,x_3)}$ layer by layer for $x_1 = 0, 1, \dots, L-1$, alternating between two banks of $L^2$ variable names: once layer $x_1$ is quantified, assert shared edge-state incidence $\exists y\,(\Inc(\alpha,y)\land\Inc(\alpha',y))$ across all edges within layer $x_1$ and between layers $x_1 - 1$ and $x_1$, then reuse layer $(x_1 - 1)$'s $L^2$ variable names to quantify layer $x_1 + 1$. Total distinct variable names: $4 + 2L^2 + O(1) = 2L^2 + O(1)$. Setting all face vectors and scalars to zero satisfies this sentence in $\A_0$, whereas in $\A_{\one_o}$ any globally compatible family $(\alpha_v)_{v \in V}$ induces edge scalars $(z_e)_{e \in E}$ satisfying $0 = \sum_{v \in V}\sum_{e \ni v}\epsilon_{ve}z_e = \sum_{v \in V} (\one_o)_v = 1$ in $\F$, impossible.
\end{proof}

\subsection{Linear-width central homogeneity in the expansion}\label{subsec:homogeneity}

\begin{proposition}[Quantitative $K$-homogeneity]\label{prop:hom}
There exists an absolute constant $C_0 > 0$ such that, for every $L \ge 2$, every $b \in \F^V$, and every $r \ge 0$, any two $r$-tuples $\bar{a}, \bar{a}'$ in $\A_b^+$ having the same $C^{\lceil C_0(r+1) \rceil}$ type lie in the same $K$-orbit ($\bar{a}' = k\cdot\bar{a}$ for some $k \in K$).
\end{proposition}

\begin{proof}
For $r = 0$ take $k = 0$. Assume $r \ge 1$ and equality of $C^M$ types for $M = \lceil C_0(r+1) \rceil$ with $C_0$ chosen below. Label-class formulas $\psi_\ell$ (width~$2$) force $a_i$ and $a'_i$ to share the same block and face vectors for each $1 \le i \le r$. Let $T \subseteq E$ be the union of footprints of $\bar{a}$, so $|T| \le 6r$. Whenever $a_i$ touches $e \in T$, its state $s_i(e) \in Y_e$ is either $a_i$ itself or the unique $y$ satisfying $\Inc(a_i,y) \land \psi_{\ell_{i,e}}(y)$, where $\ell_{i,e}$ is the fixed edge label obtained by restricting the known configuration label of $a_i$ to $e$. If $a_i$ and $a_j$ both touch $e \in T$, testing the raw difference $D_\delta(s_i(e), s_j(e))$ requires at most $r + 3$ variable names, so $z(s'_j(e)) - z(s'_i(e)) = z(s_j(e)) - z(s_i(e))$, meaning $p_e := z(s'_i(e)) - z(s_i(e)) \in \F$ depends only on $e \in T$. Extend $p$ by $0$ on $E \setminus T$. Solving $\partial\tilde{k} = -\partial p$ on spanning trees of $(V, E\setminus T)$ shows that $p|_T$ extends to $k = p + \tilde{k} \in K$ if and only if $\sum_{v \in U}(\partial p)_v = 0$ for every connected component $U$ of $(V, E\setminus T)$.

Suppose extension fails. Since $\sum_{v \in V}(\partial p)_v = 0$, at least two components of $(V, E\setminus T)$ have nonzero sum, so some component $U$ satisfies $\sum_{v \in U}(\partial p)_v \ne 0$ and $u := |U| \le L^3/2$. Notice that the grid edge boundary $\delta U$ satisfies $\delta U \subseteq T$, so $|\delta U| \le 6r$. Let $A_{12}, A_{13}, A_{23}$ be the indicators of the three coordinate-plane projections of $U$. By Cauchy--Schwarz applied first in $x_3$ and then in $(x_1,x_2)$ (the discrete three-dimensional projection bound, cf.~\cite[pp.~961--962]{loomisWhitney1949}),
\[
  u \le \sum_{x_1,x_2} A_{12}(x_1,x_2)\sum_{x_3} A_{13}(x_1,x_3)A_{23}(x_2,x_3) \le (|A_{12}|\cdot|A_{13}|\cdot|A_{23}|)^{1/2},
\]
so some projection has cardinality at least $u^{2/3}$. At most $u/L \le u/(2u)^{1/3} = 2^{-1/3}u^{2/3}$ fibers of that projection contain all $L$ vertices, and every incomplete nonempty fiber contributes an edge to $\delta U$. Putting $c_0 = 1 - 2^{-1/3} > 0$, we obtain $c_0 u^{2/3} \le |\delta U| \le 6r$.

We construct a formula $\Phi(x_1,\dots,x_r)$ holding on $\bar{a}$ and failing on $\bar{a}'$, adapting~\cite[Proposition~13]{openaiCPT2026} with a recursive vertex separator. Externally fix at each $v \in U$ a reference configuration $\alpha^{\mathrm{ref}}_v \in X_v(\A_b)$ and its states $s^{\mathrm{ref}}_{v,e} = y_e(\alpha^{\mathrm{ref}}_v)$ ($e \in \starv(v)$), and for each $e \in \delta U \subseteq T$ fix an index $i(e) \in \{1,\dots,r\}$ touching $e$, with unique endpoint $v(e) \in U$. Retain $x_1,\dots,x_r$ and bind one variable $y^{\mathrm{bd}}_e$ to the state on $e$ determined by $x_{i(e)}$ for each $e \in \delta U$ ($\le r + 6r = 7r$ retained names). The formula existentially guesses at each $v \in U$ a configuration $\hat{\alpha}_v$ and incident states $(\hat{s}_{v,e})_{e \ni v}$ ($\le 7$ variables per vertex) in the label classes of $\alpha^{\mathrm{ref}}_v$ and $s^{\mathrm{ref}}_{v,e}$ with $\Inc(\hat{\alpha}_v, \hat{s}_{v,e})$, enforcing $D_{\delta^{\mathrm{int}}_e}(\hat{s}_{v,e}, \hat{s}_{w,e})$ with $\delta^{\mathrm{int}}_e = z(s^{\mathrm{ref}}_{w,e}) - z(s^{\mathrm{ref}}_{v,e})$ on every internal edge $e = (v \to w) \in E(U)$ (including internal edges in $T$), and $D_{\delta^{\mathrm{bd}}_e}(\hat{s}_{v(e),e}, y^{\mathrm{bd}}_e)$ with $\delta^{\mathrm{bd}}_e = z(s_{i(e)}(e)) - z(s^{\mathrm{ref}}_{v(e),e})$ on every $e \in \delta U$. Clearly $\hat{\alpha}_v = \alpha^{\mathrm{ref}}_v$ witnesses $\Phi(\bar{a})$. Were $\Phi(\bar{a}')$ satisfied, the differences $\Delta z_{v,e} = z(\hat{s}_{v,e}) - z(s^{\mathrm{ref}}_{v,e})$ would satisfy $\sum_{e \ni v}\epsilon_{ve}\Delta z_{v,e} = b_v - b_v = 0$ at every $v \in U$, agree across every internal edge of $U$, and equal $p_e$ on every $e \in \delta U$, yielding $0 = \sum_{v \in U}\sum_{e \ni v}\epsilon_{ve}\Delta z_{v,e} = \sum_{v \in U}(\partial p)_v \ne 0$, a contradiction.

To bound variable names in $\Phi$, decompose any induced subset $W \subseteq U$ of $v = |W|$ vertices recursively: if $v < 16$, quantify all $v \le 15$ vertices directly ($\le 105$ local variables); if $v \ge 16$, put $q = \lfloor (v/2)^{1/3} \rfloor \ge 2$ and remove a least populated residue class modulo $q$ in each of the three coordinates, removing $|S| \le 3\lfloor v/q \rfloor \le 6\cdot 2^{1/3} v^{2/3}$ vertices and splitting $W \setminus S$ into sub-boxes $W_1,\dots,W_m$ of side at most $q-1$, each of size at most $(q-1)^3 < v/2$, with no grid edges between distinct $W_\beta$. Quantify $S$ first, impose all constraints whose endpoints are now bound, and take the conjunction over $\beta$ of the recursive subformulas on $W_\beta$: because distinct $W_\beta$ share no constraints, existential witnesses combine independently and sibling subformulas reuse the identical local variable pool. Along any root-to-leaf branch, active local names never exceed
\[
  105 + 7\sum_{j=0}^{\infty} 6\cdot 2^{1/3}(u/2^j)^{2/3} = 105 + \frac{42\cdot 2^{1/3}}{1 - 2^{-2/3}}\,u^{2/3} \le 105 + \frac{42\cdot 2^{1/3}}{(1 - 2^{-2/3})c_0}\,6r,
\]
plus $7r$ retained names and $1$ reusable class-test name, which is at most $C_0(r+1)$ for an absolute constant $C_0$, contradicting $C^M$-equivalence.
\end{proof}

\section{Direct set transport and evaluation lower bounds}\label{sec:eval}

\subsection{Local-data structures and recursive transport}\label{subsec:local-data}
To apply our lower-bound machinery uniformly to the original grids, flag complexes, and graph maps without encoding set-level interpreters, we axiomatize the local footprint properties used by transport.

\begin{definition}[Local-data conditions]\label{def:local-conditions}
Let $L \ge 2$ and $b, b' \in \F^V$ on $V = V_{L,L,L}$, with shift cosets $P_T$ as in~\eqref{eq:shift-coset}. Two finite structures $\B_b, \B_{b'}$ over a common vocabulary of unary and binary relations (with unary predicates encoded as diagonal binary relations) satisfy the \emph{local conditions} with footprint bound $d_0 \in \NN$ if $H$ acts on both by automorphisms and their atom universes are partitioned into identically indexed blocks $J$, each assigned an edge footprint $T_J \subseteq E$ of size $|T_J| \le d_0$ and $|T_J|<L^2$ (both $J$ and $T_J$ may be external to the vocabulary), such that:
\begin{enumerate}
\item $K$ preserves each block $J$ and acts on $J$ through $K|_{T_J}$ (so $K_{T_J}$ fixes $J$ pointwise);
\item for every $p \in P_{T_J}$ there is a bijection $f_p : J(\B_b) \xrightarrow{\sim} J(\B_{b'})$, whose inverse is the reverse-comparison bijection $f'_{-p} : J(\B_{b'}) \xrightarrow{\sim} J(\B_b)$ for $-p \in -P_{T_J}$, satisfying
\begin{equation}\label{eq:block-equivariance}
  f_{p + k|_{T_J}}(x) = k\cdot f_p(x) = f_p(k\cdot x) \qquad (x \in J(\B_b),\ k \in K);
\end{equation}
\item for any one or two atoms $x_1 \in J_1(\B_b)$, $x_2 \in J_2(\B_b)$ with $|T_{J_1}\cup T_{J_2}| < L^2$ and any $p \in P_{T_{J_1}\cup T_{J_2}}$, the pair $(f_{p|_{T_{J_1}}}(x_1), f_{p|_{T_{J_2}}}(x_2))$ satisfies exactly the same vocabulary relations in $\B_{b'}$ as $(x_1, x_2)$ in $\B_b$.
\end{enumerate}
\end{definition}

Condition~(2) implies $|\B_b| = |\B_{b'}|$. Section~\ref{subsec:local-shifts} verified Definition~\ref{def:local-conditions} for $\A_b, \A_{b'}$ with $d_0 = 6$. Over $\B_b$, let $\HF(\B_b)$ be the hereditarily finite domain over the atoms of $\B_b$, keeping atoms distinct from sets (in particular from $\emptyset$) and evaluating input relations as false whenever any argument is a set. For $s \ge d_0$, let $D_s(\B_b) \subseteq \HF(\B_b)$ consist of all objects $x$ such that $x$ and every $y \in \TC(x)$ each admit an edge $K$-support of size at most $s$. Then $D_s(\B_b)$ is closed under membership and contains all atoms of $\B_b$ and all pure hereditarily finite sets.

\begin{lemma}[Direct transport on supported domains]\label{lem:transport}
Assume Definition~\ref{def:local-conditions}, $d_0 \le s$, and $\max\{3, m\}s < L^2$. Then $D_s(\B_b)$ and $D_s(\B_{b'})$ satisfy the same $C^m$ sentences over membership, atomhood, equality, and the input predicates. More precisely, assign each atom $x \in J$ canonical footprint $T_x = T_J$ and each set $x \in D_s$ its first edge $K$-support $T_x \subseteq E$ ($|T_x| \le s$) in a common fixed external linear order on $\{T \subseteq E : |T| \le s\}$ with $\emptyset$ first. There are shift-indexed maps $\Phi_p : \{x \in D_s(\B_b) : T_x = T\} \to D_s(\B_{b'})$ ($p \in P_T$, $|T| \le s$) such that:
\begin{enumerate}
\item $\Phi_p(kx) = k\Phi_p(x) = \Phi_{p+k|_T}(x)$ for all $k \in K$, $\Stab_K(\Phi_p(x)) = \Stab_K(x)$, $T_{\Phi_p(x)} = T_x$, and reverse transport $\Psi_{-p}$ satisfies $\Psi_{-p}(\Phi_p(x)) = x$ and $\Phi_p(\Psi_{-p}(x')) = x'$;
\item under any common shift $p \in P_{T_x \cup T_y}$, $(x,y) \mapsto (\Phi_{p|_{T_x}}(x), \Phi_{p|_{T_y}}(y))$ preserves and reflects equality, membership, atomhood, and all input relations;
\item any joint match of $k \le m-1$ objects extends to a bijection $F : D_s(\B_b) \xrightarrow{\sim} D_s(\B_{b'})$ jointly matching every $(k+1)$-st object, and for $m \ge 3$ matched objects have equal strict-descendant counts $|\TC(\Phi_p(x))| = |\TC(x)|$.
\end{enumerate}
\end{lemma}

\begin{proof}
We specialize the recursive shift of~\cite[Equation~(5.2) and Lemma~5.2]{sheshadri2026} with an explicit inverse. Because $K$ is abelian and preserves atom blocks, $T_{kx} = T_x$ for all $x \in D_s$ and $k \in K$. For an atom $x \in J(\B_b)$ and $p \in P_{T_J}$, set $\Phi_p(x) = f_p(x) \in J(\B_{b'})$. For a set $x \in D_s(\B_b)$ and $p \in P_{T_x}$, define recursively by rank
\begin{equation}\label{eq:phi-rec}
  \Phi_p(x) = \bigl\{\Phi_{q|_{T_y}}(y) : y \in x,\ q \in P_{T_x \cup T_y},\ q|_{T_x} = p\bigr\},
\end{equation}
noting $|T_x \cup T_y| \le 2s < L^2$. By rank induction and~\eqref{eq:block-equivariance}, reindexing $q' = q + k|_{T_x \cup T_y}$ gives $\Phi_{p+k|_{T_x}}(x) = k\Phi_p(x)$ and $\Phi_p(kx) = k\Phi_p(x)$. When $k \in K_{T_x}$, $k|_{T_x} = 0$ yields $k\Phi_p(x) = \Phi_p(x)$, so $T_x$ supports $\Phi_p(x)$ and $\Phi_p(x) \in D_s(\B_{b'})$.

We prove joint injectivity by strong induction on $\max(\rank(x),\rank(y))$: suppose $p \in P_{T_x \cup T_y}$ and $\Phi_{p|_{T_x}}(x) = \Phi_{p|_{T_y}}(y)$. Atoms map to atoms and sets to sets; the atom case holds by disjointness of blocks and bijectivity of $f_{p|_{T_J}}$. Assume $x, y$ are sets and let $u \in x$. Because $|T_x \cup T_y \cup T_u| \le 3s < L^2$, Lemma~\ref{lem:giant-coset} extends $p$ to $q \in P_{T_x \cup T_y \cup T_u}$. Then $\Phi_{q|_{T_u}}(u) \in \Phi_{p|_{T_x}}(x) = \Phi_{p|_{T_y}}(y)$, so $\Phi_{q|_{T_u}}(u) = \Phi_{r_0|_{T_v}}(v)$ for some $v \in y$ and $r_0 \in P_{T_y \cup T_v}$ with $r_0|_{T_y} = p|_{T_y}$. Since $|T_y \cup T_v \cup T_u| \le 3s < L^2$, extend $r_0$ to $r \in P_{T_y \cup T_v \cup T_u}$. Both $q|_{T_y \cup T_u}$ and $r|_{T_y \cup T_u}$ lie in $P_{T_y \cup T_u}$ and restrict to $p|_{T_y}$ on $T_y$; by the final assertion of Lemma~\ref{lem:giant-coset}, $(q - r)|_{T_y \cup T_u} = k|_{T_y \cup T_u}$ for some $k \in K_{T_y}$. Hence
\[
  \Phi_{r|_{T_u}}(ku) = k\Phi_{r|_{T_u}}(u) = \Phi_{r|_{T_u}+k|_{T_u}}(u) = \Phi_{q|_{T_u}}(u) = \Phi_{r|_{T_v}}(v).
\]
As $r|_{T_{ku}\cup T_v} \in P_{T_{ku}\cup T_v}$ is a common shift and $\max(\rank(ku),\rank(v)) < \max(\rank(x),\rank(y))$, the induction hypothesis gives $ku = v \in y$. Since $k \in K_{T_y}$ fixes $y$, $u = k^{-1}v \in y$. Symmetry gives $y \subseteq x$, so $x = y$.

Membership preservation under $p \in P_{T_u \cup T_y}$ is immediate from~\eqref{eq:phi-rec} with $q = p$; conversely, if $\Phi_{p|_{T_u}}(u) \in \Phi_{p|_{T_y}}(y)$, choosing $v \in y$ and $r_0 \in P_{T_y \cup T_v}$ and extending $r_0$ to $r \in P_{T_y \cup T_v \cup T_u}$ as above gives $\Phi_{r|_{T_u}}(ku) = \Phi_{r|_{T_v}}(v)$, hence $ku = v \in y$ by joint injectivity, so $u \in y$. Input relations hold by Definition~\ref{def:local-conditions}(3). Applying joint injectivity to $(x, kx)$ under $p \in P_{T_x}$ yields $k\Phi_p(x) = \Phi_p(x) \iff \Phi_p(kx) = \Phi_p(x) \iff kx = x$, so $\Stab_K(\Phi_p(x)) = \Stab_K(x)$ and $T_{\Phi_p(x)} = T_x$ (for sets by identical $K$-supports, for atoms by block preservation). Defining reverse transport $\Psi$ by the same recursion over $-P_T$, rank induction gives $\Psi_{-p}(\Phi_p(x)) = x$: every $y \in x$ returns via $q$ and $-q$, while any other $-r$ extending $-p$ on $T_x \cup T_y$ satisfies $(q - r)|_{T_x \cup T_y} = k|_{T_x \cup T_y}$ with $k \in K_{T_x}$, returning $\Psi_{-r|_{T_y}}(\Phi_{r|_{T_y}}(ky)) = ky \in x$. The reverse identity is symmetric, and pure sets ($T_x = \emptyset$) satisfy $\Phi_\emptyset(x) = x$.

Given $k \le m-1$ objects matched by $p_0 \in P_{T_0}$ ($|T_0| \le (m-1)s$), for each $T \subseteq E$ with $|T| \le s$ choose $p_T \in P_{T_0 \cup T}$ extending $p_0$ ($|T_0 \cup T| \le ms < L^2$); the disjoint union $F = \bigsqcup_{|T|\le s} \Phi_{p_T|_T}$ across canonical-support fibers is a bijection $D_s(\B_b) \xrightarrow{\sim} D_s(\B_{b'})$ matching repeated values as well. Standard $C^m$ formula induction follows. Finally, for $m \ge 3$, existence of a positive-length membership chain of length $\le R$ from $x$ to $y$ is expressible in $C^3$ by recycling the intermediate pebble; taking $R > \max(\rank(x), \rank(\Phi_p(x)))$ equates $|\TC(x)|$ and $|\TC(\Phi_p(x))|$.
\end{proof}

\subsection{Exact choiceless evaluation semantics and one-sided cost bound}\label{subsec:semantics}

\begin{definition}[Ordinary choiceless set syntax and bounded evaluation]\label{def:choiceless-semantics}
Following~\cite[Section~2]{ls2024} and~\cite[Sections~2.1 and~9.1]{openaiWSC2026}, terms and formulas in free-variable contexts are generated inductively by:
\begin{itemize}
\item \emph{Terms:} variables $x_i$, empty set $\emptyset$, atom set $\mathsf{Atoms}$, unordered pair $\{t_1, t_2\}$, union $\bigcup t_1=\{z:\exists y\in t_1,\ z\in y\}$ (atoms have no members), unique element $\mathsf{Unique}(t_1)$ (returning $y$ if $t_1 = \{y\}$ is a singleton set, and $\emptyset$ otherwise, including on atoms), cardinality $\mathsf{Card}(t_1)$ (returning the finite von Neumann ordinal $|t_1|$ on sets, and $0 = \emptyset$ on atoms), guarded comprehension $\{t_{\mathrm{body}}(x) : x \in t_{\mathrm{range}},\ \varphi_{\mathrm{guard}}(x)\}$, and iteration $\mathsf{Iter}(t_{\mathrm{step}})$.
\item \emph{Formulas:} equality $t_1 = t_2$, binary input relations $R(t_1, t_2)$ (false if $t_1$ or $t_2$ is a set), negation $\neg\varphi_1$, conjunction $\varphi_1 \land \varphi_2$, and disjunction $\varphi_1 \lor \varphi_2$.
\end{itemize}
Evaluation on a finite structure $\B$ of size $N = |\B|$ is eager on Boolean connectives and function arguments; in a comprehension, if $t_{\mathrm{range}}$ evaluates to an atom the result is $\emptyset$, and otherwise $\varphi_{\mathrm{guard}}$ is evaluated on every member of the range and $t_{\mathrm{body}}$ is evaluated \emph{precisely} on those members satisfying $\varphi_{\mathrm{guard}}$. At each syntactic occurrence of $\mathsf{Iter}(t_{\mathrm{step}})$, fix nonnegative integers $P = P_{\mathrm{occ}}(N)$ (the \emph{clock}) and $Q = Q_{\mathrm{occ}}(N)$ (the \emph{size bound}) depending only on the occurrence and $N$. Starting at $a_0 = \emptyset$, perform for $j = 0, 1, \dots, P$ in order:
\begin{enumerate}
\item if $|\TC(a_j)| > Q$, terminate and return $\emptyset$, where $\TC(a)$ is the finite set of \emph{distinct} objects reachable from $a$ by membership chains of length at least~$1$;
\item otherwise ($a_j$ is an \emph{admitted state}), evaluate $a_{j+1} = \lsem t_{\mathrm{step}} \rsem(a_j, \bar{u})$ with the retained parameters $\bar{u}$; if $a_{j+1} = a_j$, terminate and return $a_j$; else proceed to $j+1$, returning $\emptyset$ if $j = P$ completes without $a_{P+1} = a_P$.
\end{enumerate}
The \emph{full evaluation trace} $\mathcal{T}(\psi, \B)$ of a sentence $\psi$ on $\B$ is the membership closure of $\mathsf{Atoms} \cup \{\emptyset\}$ together with all parameter tuples' entries and all term values produced at every activated subterm evaluation (including rejected candidates $a_{j+1}$ with $|\TC(a_{j+1})| > Q$ and all subcomputations of their steps).
\end{definition}

Note that setting $P = Q = \max(0, \lfloor p(N) \rfloor)$ for $p \in \mathbb{R}[t]$ at every occurrence for one common $p$ recovers the ordinary set-term evaluation of~\cite{openaiWSC2026} (\texttt{WitnessedChoice/Model.lean}, lines~479--490); even $P = 0$ tests $|\TC(\emptyset)| = 0 \le Q$ and evaluates $a_1$. Because evaluation is deterministic and choice-free, $\mathcal{T}(\psi, \B)$ is finite and $\Aut(\B)$-invariant.

\begin{proposition}[Both-input lower bounds under local conditions]\label{prop:cost}
Suppose a sequence of pairs $(\B_{L,0}, \B_{L,\one_o})$ satisfies Definition~\ref{def:local-conditions} with constant footprint bound $d_0$ and polynomial universe size $N_L = |\B_{L,0}| = |\B_{L,\one_o}| \le C_* L^\kappa$. Fix any sentence $\psi$ and size-dependent finite cutoffs $(P_{\mathrm{occ}}(N_L), Q_{\mathrm{occ}}(N_L))$ as in Definition~\ref{def:choiceless-semantics}. There is $c > 0$ depending only on $\psi$, $d_0$, $C_*$, and $\kappa$ such that at every sufficiently large $L$ where $\psi$ separates $\B_{L,0}$ from $\B_{L,\one_o}$, \emph{on each of $\B_{L,0}$ and $\B_{L,\one_o}$ separately}, some $z \in \mathcal{T}(\psi, \B_{L,b})$ satisfies $|Hz| \ge 3^{cL}$ and some admitted iteration state $a$ satisfies $|\TC(a)| \ge 3^{cL}$.
\end{proposition}

\begin{proof}
By symmetry between $b = 0$ and $b' = \one_o$ in Definition~\ref{def:local-conditions}, fix one side as $\B_1$ and the other as $\B_2$. Let $r$ be the maximum number of free variables of any subterm or subformula of $\psi$, put $m = r + 6 \ge 6$, and set $s = \lfloor (L^2 - 1)/m \rfloor$. Take $L$ large enough that $s \ge d_0$; then $\max\{3,m\}s = ms < L^2$, so Lemma~\ref{lem:transport} applies.

We first claim that $\mathcal{T}(\psi, \B_1) \not\subseteq D_s(\B_1)$ whenever $\psi$ separates $\B_1$ and $\B_2$. Assume toward a contradiction that $\mathcal{T}(\psi, \B_1) \subseteq D_s(\B_1)$ (imposing \emph{no} advance hypothesis on $\mathcal{T}(\psi, \B_2)$). We prove by structural induction on subexpressions of $\psi$ that for every activated assignment $\bar{a} = (a_1,\dots,a_k)$ ($k \le r$) on $\B_1$:
\begin{itemize}
\item for a subformula $\varphi(\bar{x})$, any joint match $\bar{a}'$ of $\bar{a}$ under $p_0 \in P_{\bigcup_i T_{a_i}}$ satisfies $\lsem \varphi \rsem_{\B_2}(\bar{a}') = \lsem \varphi \rsem_{\B_1}(\bar{a})$;
\item for a subterm $t(\bar{x})$ with actual value $v = \lsem t \rsem_{\B_1}(\bar{a}) \in \mathcal{T}(\psi,\B_1) \subseteq D_s(\B_1)$, for \emph{every} shift $p \in P_{(\bigcup_i T_{a_i})\cup T_v}$ matching $\bar{a}$ to $\bar{a}'$, one has $\lsem t \rsem_{\B_2}(\bar{a}') = \Phi_{p|_{T_v}}(v)$.
\end{itemize}
Because $\lsem t \rsem_{\B_2}(\bar{a}')$ depends only on $\bar{a}'$ (hence only on $p_0 = p|_{\bigcup_i T_{a_i}}$), verifying $\lsem t \rsem_{\B_2}(\bar{a}') = \Phi_{p|_{T_v}}(v)$ for \emph{one} chosen extension $p$ of $p_0$ immediately establishes it for every extension $p'$ of $p_0$ (indeed $p' - p = k$ on $(\bigcup_i T_{a_i})\cup T_v$ with $k \in \bigcap_i K_{T_{a_i}} \le \Stab_K(\bar{a}) \le \Stab_K(v)$, so $\Phi_{p'|_{T_v}}(v) = k\Phi_{p|_{T_v}}(v) = \Phi_{p|_{T_v}}(kv) = \Phi_{p|_{T_v}}(v)$).

Variables, $\emptyset$, atomic equality, input predicates, and Boolean connectives follow directly from Lemma~\ref{lem:transport}(2). For $\mathsf{Atoms}$, $T_{\mathsf{Atoms}} = \emptyset$ and $\Phi_\emptyset(\mathsf{Atoms}_{\B_1}) = \bigsqcup_J f_{p_J}(J(\B_1)) = \mathsf{Atoms}_{\B_2}$. For $v=\{v_1,v_2\}$, extend $p$ on $T_{\bar{a}}\cup T_v$ to include $T_{v_1}$ and $T_{v_2}$ ($\le r+3$ objects), writing $T_{\bar a}=\bigcup_i T_{a_i}$. The extension bijection matches all members of $v$ in both directions, so the target pair is exactly its image. Similarly, for $\bigcup t_1$ with $u = \lsem t_1 \rsem_{\B_1}(\bar{a})$, extend $p$ to include $T_u$ ($\le r+2$ objects), noting that $D_s(\B_2)$ is membership-closed so every $z' \in w' \in u' \in D_s(\B_2)$ lies in $D_s(\B_2)$ and pulls back via two applications of Lemma~\ref{lem:transport}(3) (retaining at most $4 \le m$ objects $\{v,u,w,z\}$) to $z \in w \in u$. Similarly, the extension bijection $F : D_s(\B_1) \xrightarrow{\sim} D_s(\B_2)$ restricts to a bijection between members of $u$ and members of $u'$, preserving atomhood, singletonhood, and exact cardinality, which handles $\mathsf{Unique}(t_1)$ and $\mathsf{Card}(t_1)$ (as pure ordinals are fixed by $\Phi_\emptyset$).

For comprehension $v = \{t_{\mathrm{body}}(\bar{a},x) : x \in u,\ \varphi_{\mathrm{guard}}(\bar{a},x)\}$, extend $p$ on $T_{\bar{a}}\cup T_v$ to $p_1$ including $T_u$ ($\le r+2$ objects), giving $u' = \lsem t_{\mathrm{range}} \rsem_{\B_2}(\bar{a}') = \Phi_{p_1|_{T_u}}(u)$ and $v' = \Phi_{p_1|_{T_v}}(v)$. If $u$ is an atom, so is $u'$ and both return $\emptyset$. Otherwise the extension bijection $F$ from $p_1$ pairs members $x \in u$ with $x' = F(x) \in u'$ ($\le r+3$ objects). By induction on $\varphi_{\mathrm{guard}}$, $x'$ passes the guard on $\B_2$ if and only if $x$ passes on $\B_1$. For each $x$ passing the guard, $w_x = \lsem t_{\mathrm{body}} \rsem_{\B_1}(\bar{a},x)$ was activated on $\B_1$ and lies in $D_s(\B_1)$; extending the joint shift $p_x$ for $(\bar a,v,u,x)$ to $\tilde{p}_x$ including $T_{w_x}$ ($\le r+4 \le m$ objects) gives $\lsem t_{\mathrm{body}} \rsem_{\B_2}(\bar{a}',x') = \Phi_{\tilde{p}_x|_{T_{w_x}}}(w_x) \in v'$. Conversely, any $z' \in v'$ lies in $D_s(\B_2)$ by membership closure, pulls back via an extension bijection from $p_1$ to $z \in v$ ($\le r+3$ objects), so $z$ equals $\lsem t_{\mathrm{body}} \rsem_{\B_1}(\bar{a},x)$ for some guard-passing $x \in u$; extending once more to $T_x$ ($\le r+4 \le m$ objects) produces $x' \in u'$ passing the guard on $\B_2$ with $\lsem t_{\mathrm{body}} \rsem_{\B_2}(\bar{a}',x') = z'$. Thus $\lsem \text{comprehend} \rsem_{\B_2}(\bar{a}') = v'$.

For $\mathsf{Iter}(t_{\mathrm{step}})$, $|\B_1| = |\B_2| = N_L$ ensures identical cutoffs $(P, Q)$. Retain $(\bar{a}, v) \leftrightarrow (\bar{a}', v')$ and carry a matched current state $a_j \leftrightarrow a'_j$ starting at $\emptyset \leftrightarrow \emptyset$ ($\le r+2$ objects). At each $j \in \{0,\dots,P\}$, Lemma~\ref{lem:transport}(3) ($m \ge 3$) gives $|\TC(a'_j)| = |\TC(a_j)|$, so the size guard triggers simultaneously. Whenever $|\TC(a_j)| \le Q$, $a_{j+1} = \lsem t_{\mathrm{step}} \rsem_{\B_1}(\bar{a},a_j)$ was activated and belongs to $\mathcal{T}(\psi,\B_1) \subseteq D_s(\B_1)$; extending the shift to $T_{a_{j+1}}$ ($\le r+3 \le m$ objects) gives $a'_{j+1} = \Phi(a_{j+1})$, and joint injectivity on $(a_j, a_{j+1})$ equates $a'_{j+1} = a'_j$ with $a_{j+1} = a_j$. Forgetting $a_j$ restores $\le r+2$ retained objects for $j+1$. Hence termination, rejection, stationarity at $P$, and the output value all match. At the root sentence ($k = 0$), $\psi$ takes the same truth value on $\B_1$ and $\B_2$, contradicting separation.

Consequently some $z_0 \in \mathcal{T}(\psi, \B_1)$ fails to lie in $D_s(\B_1)$, so some $z \in \{z_0\}\cup\TC(z_0) \subseteq \mathcal{T}(\psi,\B_1)$ admits no edge $K$-support of size $\le s$. By Theorem~\ref{thm:central-support}(2), $|Hz| = 3^h$ satisfies $a_*\lfloor a_*/2 \rfloor > s \ge L^2/(2m)$ for large $L$, forcing $h \ge c_1 L$ with $c_1 = 1/\sqrt{m} > 0$.

Finally, let $B$ be the maximum of $|\TC(a)|$ over all admitted iteration states $a$ encountered during evaluation of $\psi$ on $\B_1$ ($B = 0$ if none). Define hereditary size $\operatorname{hs}(x) = |\TC(x)| + 1$. Structural induction from leaves to root assigns each subterm $t$ a polynomial $q_t(N, B, R)$ depending only on the syntax of $t$ (independent of all clocks $P$ and cutoffs $Q$) such that $\operatorname{hs}(\lsem t \rsem_{\B_1}(\bar{u})) \le q_t(N_L, B, R)$ for each activated assignment satisfying $\sum_i \operatorname{hs}(u_i) \le R$. Indeed $\mathsf{Atoms}$ has $\operatorname{hs} = N_L + 1$, comprehension evaluates at most $\operatorname{hs}(u_{\mathrm{range}})$ body values on arguments of sum $\le R + \operatorname{hs}(u_{\mathrm{range}})$, and $\mathsf{Iter}$ returns only $\emptyset$ or an admitted state ($\operatorname{hs} \le B + 1$). Descending the finite syntax tree of $\psi$ from the empty tuple ($R = 0$, orbit~$1$): at a comprehension range $u$ fixed by $\Stab_H(\bar{u})$, choosing $x \in u$ multiplies $|H\cdot\bar{u}|$ by at most $|u| < \operatorname{hs}(u) \le q_{\mathrm{range}}(N_L,B,R)$; at a step actually evaluated at iteration index $j \le P$, determinism and $H$-equivariance force $\Stab_H(\bar{u}) \le \Stab_H(a_j)$, so $|H\cdot(\bar{u}, a_j)| = |H\cdot\bar{u}|$ with multiplier $1$ independent of $j$ and $P$, while $\operatorname{hs}(a_j) \le B + 1$ bounds even a rejected step value $a_{j+1}$ by $\operatorname{hs}(a_{j+1}) \le q_{\mathrm{step}}(N_L, B, R + B + 1)$. This argument bounds the hereditary size and orbit size at each activation by induction down the fixed depth. Passing to the free-variable subtuple can only decrease both bounds. Every $z \in \mathcal{T}(\psi,\B_1)$ is either an atom ($|Hz| \le N_L$), $\emptyset$, an activated term output $w$ ($|Hw| \le |H\cdot\bar{u}|$), or a member of $\TC(w)$ ($|Hz| \le |Hw|\cdot|\TC(w)|$). Hence every $z \in \mathcal{T}(\psi,\B_1)$ satisfies $|Hz| \le (N_L + B + 2)^{d_\psi}$ for a syntax constant $d_\psi$. Combining $(C_* L^\kappa + B + 2)^{d_\psi} \ge 3^{c_1 L}$ yields $B \ge 3^{cL}$ for large separating $L$ after shrinking $c \in (0, c_1]$.
\end{proof}

\section{Matching \texorpdfstring{$3^{O(L)}$}{3\^{}O(L)} evaluation by a double sweep}\label{sec:sweep}

\subsection{Coordinate frames, kernel sign filter, and observable face labels}\label{subsec:frames-signs}
We now construct a fixed sentence in Definition~\ref{def:choiceless-semantics} deciding $\sum_{v \in V} b_v = 0$ on $\A_b$ ($V = V_{L,L,L}$, $L \ge 2$) using only the eight input relations and $3^{O(L)}$ trace objects. By comprehension, form the vertex-block family $\mathcal{V} = \{[\alpha]_{\VB} : \alpha \in \Cf\}$, the edge-block family $\mathcal{E} = \{[y]_{\EB} : y \in \Ed\}$, their bipartite incidence relation, and the family $\mathcal{F}$ of elementary faces, identified with simple four-cycles $\{Y_{e_1},Y_{e_2},Y_{e_3},Y_{e_4}\} \subseteq \mathcal{E}$. One polynomial iteration computes all block graph distances $\dist(X_u, X_v)$ as finite von Neumann ordinals by expanding distance shells until stationary. Identify the eight degree-three corner blocks $\mathcal{C} \subseteq \mathcal{V}$, recover the ordinal $L - 1 = \min\{\dist(C_0, C') : C_0 \ne C' \in \mathcal{C}\}$, and form all $48$ candidate corner frames $\Phi = (C_0, C_1, C_2, C_3) \in \mathcal{C}^4$ with $C_1,C_2,C_3$ distinct at distance $L-1$ from $C_0$. For each $X_v \in \mathcal{V}$ and $i \in \{1,2,3\}$, $2x^{\Phi}_i(X_v)$ is the unique ordinal $m \le 2(L-1)$ satisfying $m + \dist(C_i, X_v) = \dist(C_0, X_v) + (L-1)$ (where ordinal addition counts tagged disjoint unions), determining the frame coordinates $(x^{\Phi}_1, x^{\Phi}_2, x^{\Phi}_3) \in \{0,\dots,L-1\}^3$ and tentative edge incidences $\epsilon^{\Phi}_{ve} \in \{0, \pm 1\}$.

On each face $f \in \mathcal{F}$, equality of the $f$-vector $u_f \in \F^2$ across states on its four bounding edges is observable without coordinates~\cite[Lemma~5.2]{openaiWSC2026}: on two adjacent edges $Y_e, Y_{e'} \in f$ meeting at $X_v$, one has $F(e) \cap F(e') = \{f\}$ and $\deg(v) \ge 3$, so $u_f(y) = u_f(y')$ if and only if $\exists \alpha \in X_v\,(\Inc(\alpha,y) \land \Inc(\alpha,y'))$ (a third edge at $v$ absorbs $b_v$); on identical or opposite edges of $f$, test joint agreement with a witness state on an adjacent edge of $f$. Each of the nine values in $\F^2$ on $f$ is represented by its full equivalence class in $\bigcup_{Y_e \in f} Y_e$.

Relative to true coordinates, $\Phi$ permutes axes by some $\pi \in S_3$ and scales axis directions by signs $\eta_1,\eta_2,\eta_3 \in \{\pm 1\}$, so $\epsilon^{\Phi}_{ve} = \eta_i \epsilon_{ve}$ on edges along true axis~$i$. Retain $\Phi$ if and only if at every $X_v \in \mathcal{V}$ and for every pair $\alpha, \alpha' \in X_v$ sharing the same observable face-label class on every $f \in F(v)$, the tentative divergence difference $\sum_{e \ni v} \epsilon^{\Phi}_{ve} \delta_e(\alpha,\alpha')$ vanishes in $\F$, where $\Zrel_{\delta_e(\alpha,\alpha')}(y_e(\alpha), y_e(\alpha'))$ holds. Because $u_f(\alpha) = u_f(\alpha')$ implies $\omega(u_f(\alpha), u_f(\alpha')) = 0$, equation~\eqref{eq:delta} gives $\delta_e(\alpha,\alpha') = z_e(\alpha') - z_e(\alpha)$, which ranges over the entire hyperplane $\ker(\epsilon_{v,\cdot})$. Hence a frame $\Phi$ passes if and only if $\eta_1 = \eta_2 = \eta_3 =: \eta \in \{\pm 1\}$, leaving $12$ retained frames (all six true frames pass).

\subsection{Single-cut compression and open-face bound}\label{subsec:cut-table}
Fix a retained frame $\Phi$ with coordinates $(x,y,z)$. Order $\mathcal{V}$ lexicographically by $(x,y,z)$ and order $\mathcal{E}$ as $e_1,\dots,e_M$ ($M = |E|$) by increasing $\min(y(\text{tail}), y(\text{head})) = y(\text{frame-tail})$, breaking ties first by lexicographic frame-tail and then by increasing frame direction. For any vertex prefix $U \subseteq \mathcal{V}$, its cut $\delta U$ consists of edges with frame-tail in $U$ and frame-head outside $U$. Because $U$ is a down-set in frame coordinates (hence either a down-set or an up-set in true coordinates according as $\eta = +1$ or $\eta = -1$), every square $f \in \mathcal{F}$ meets $\delta U$ in either zero or two edges, and on any two crossing edges $\{e_1, e_2\} = f \cap \delta U$ the true boundary signs satisfy $c^f_{e_1} + c^f_{e_2} = 0$.

Scan $e_1,\dots,e_M$ for a fixed prefix $U$, putting $R_t = \{e_1,\dots,e_t\} \cap \delta U$. A valid partial assignment $\gamma = (y_e)_{e \in R_t}$ chooses $y_e \in Y_e$ agreeing in $f$-label whenever $|f \cap R_t| = 2$. Call $f \in \mathcal{F}$ \emph{open} at stage $t$ if $|f \cap R_t| = 1$ (so $|f \cap (\delta U \setminus R_t)| = 1$), writing $e(f)$ for its unique edge in $R_t$. Associate to $\gamma$ its open-face label map and hidden scalar sum $S_{R_t}(\gamma) = -\sum_{e \in R_t} z(y_e) \in \F$. For two valid assignments $\gamma, \gamma'$ on $R_t$, summing $-\delta_e(y_e, y'_e)$ from~\eqref{eq:delta} over $e \in R_t$ cancels every closed face ($|f \cap R_t| = 2$, since $u_f$ agrees on the two edges and $c^f_{e_1} + c^f_{e_2} = 0$) and yields
\begin{equation}\label{eq:open}
  d_{R_t}(\gamma, \gamma') := -\sum_{e \in R_t} \delta_e(y_e, y'_e)
  = S_{R_t}(\gamma') - S_{R_t}(\gamma) + \tfrac{1}{2}\sum_{f \text{ open at } R_t} c^f_{e(f)}\,\omega(u_f(\gamma), u_f(\gamma')).
\end{equation}
Thus $d_{R_t}$ depends only on $(S_{R_t}, (u_f)_{f\text{ open}})$, and when open labels match, $d_{R_t} = 0 \iff S_{R_t}(\gamma) = S_{R_t}(\gamma')$.

Construct stage-$t$ equivalence classes recursively without reading $S_{R_t}$: at $t = 0$, start with one class $C_{\mathrm{empty}} = \{\emptyset\}$, empty open-label map, and $d_{R_0} = 0$. If $e_t \notin \delta U$, carry the classes and tables unchanged with a dummy transition $(C, \mathrm{dummy}) \mapsto C$. If $e_t \in \delta U$, form the pool $B_t$ of all pairs $(C, y) \in \mathcal{C}_{t-1} \times Y_{e_t}$ where $y$ matches $C$'s open-label map on every $f \in F(e_t)$ open at $t-1$; update the open-label map by dropping those newly closed faces and inserting $y$'s label classes on faces of $F(e_t) \cap \{f : |f \cap \delta U| = 2\}$ not open at $t-1$; compute $d_t((C,y),(\tilde{C},\tilde{y})) = d_{t-1}(C,\tilde{C}) - \delta_{e_t}(y,\tilde{y})$; and partition $B_t$ into equivalence classes $C_{\mathrm{new}} = \{(\tilde{C},\tilde{y}) \in B_t : \text{same updated open labels and } d_t = 0\}$. By~\eqref{eq:open}, $d_t$ is well defined across representatives, every valid assignment on $R_t$ lies in a unique class, every class is nonempty, and any transition $(C, y) \in C_{\mathrm{new}}$ lifts \emph{every} realization $\gamma$ of $C$ to a realization $(\gamma, y)$ of $C_{\mathrm{new}}$.

\begin{lemma}[Open-face bound]\label{lem:open}
For every vertex prefix $U \subseteq \mathcal{V}$ and every scan index $0 \le t \le M$, at most $12L$ faces are open at $R_t$.
\end{lemma}

\begin{proof}
For $U = \emptyset$ or $U = \mathcal{V}$, $\delta U = \emptyset$. Otherwise let $a \in \{0,\dots,L-1\}$ be the $x$-coordinate of the first vertex outside $U$. Every vertex with $x < a$ lies in $U$ and every vertex with $x > a$ lies outside $U$, so any edge in $\delta U$ either lies in $\{x = a\}$ or joins that layer to a neighboring layer, at $x=a-1$ or $x=a+1$ when present; thus the lower $x$-coordinate of any face meeting $\delta U$ lies in $\{a-1, a\}$ ($2$ choices). When either side of the scan is empty there is no open face. Otherwise choose $j$ as the maximum frame-tail $y$ among processed cut edges. Then every edge in $R_t$ has $y(\text{frame-tail}) \le j$ and every edge in $\delta U \setminus R_t$ has $y(\text{frame-tail}) \ge j$. Every edge of a face $f$ has frame-tail $y$-coordinate in $\{y_{\mathrm{lo}}(f), y_{\mathrm{lo}}(f)+1\}$, so an open face $f$ (meeting both $R_t$ and $\delta U \setminus R_t$) satisfies $y_{\mathrm{lo}}(f) \le j$ and $y_{\mathrm{lo}}(f) + 1 \ge j$, giving $y_{\mathrm{lo}}(f) \in \{j-1, j\}$ ($2$ choices). With at most $L$ choices for the $z$-coordinate and $3$ face orientations, at most $2 \cdot 2 \cdot L \cdot 3 = 12L$ faces are open.
\end{proof}

\subsection{Joining successive cuts and hereditary trace bound}\label{subsec:cut-joins}
Let $U_0 = \emptyset$ and $U_k = U_{k-1} \cup \{v_k\}$ ($1 \le k \le L^3$) in frame lexicographic order. To join $U = U_{k-1}$ and $U' = U_k$, note $\delta U \triangle \delta U' = \starv(v_k)$ (edges entering $v_k$ in frame coordinates lie in $\delta U \setminus \delta U'$, and edges leaving $v_k$ lie in $\delta U' \setminus \delta U$). For \emph{each fixed} configuration $\alpha \in X_{v_k}$, scan $t = 1,\dots,M$ synchronously across the transition tables of $U$ and $U'$ starting from $\{(C_{\mathrm{empty}}, C_{\mathrm{empty}})\}$, propagating reachable pairs $(C_t, C'_t)$ via $(C_{t-1}, y_t) \to C_t$ and $(C'_{t-1}, y'_t) \to C'_t$ subject to: $y_t = y'_t \in Y_{e_t}$ when $e_t \in \delta U \cap \delta U'$; $y_t = y_{e_t}(\alpha)$ and $y'_t = \mathrm{dummy}$ when $e_t \in \delta U \setminus \delta U'$; $y_t = \mathrm{dummy}$ and $y'_t = y_{e_t}(\alpha)$ when $e_t \in \delta U' \setminus \delta U$; and $y_t = y'_t = \mathrm{dummy}$ otherwise. Take the union over $\alpha \in X_{v_k}$ of the reachable final pairs $(C_M, C'_M)$ at $t = M$.

Because $\alpha$ is held fixed throughout its scan, lifting any $\alpha$-reachable final pair $(C_M, C'_M)$ step-by-step from $t = 0$ to $t = M$ produces genuine cut assignments $\gamma$ on $\delta U$ representing $C_M$ and $\gamma'$ on $\delta U'$ representing $C'_M$ that coincide on $\delta U \cap \delta U'$ and equal $y_e(\alpha)$ on $\starv(v_k)$, whence
\begin{equation}\label{eq:join-diff}
  S_{\delta U'}(C'_M) - S_{\delta U}(C_M) = \sum_{e \in \starv(v_k)} \epsilon^{\Phi}_{v_k e}\, z_e(\alpha) = \eta \sum_{e \in \starv(v_k)} \epsilon_{v_k e}\, z_e(\alpha) = \eta b_{v_k}.
\end{equation}
At $t = M$ no faces remain open, so each final class $C_M$ on $\delta U_k$ is uniquely determined by $S_{\delta U_k}(C_M) \in \F$. Propagating reachability of final classes across $k = 1,\dots,L^3$ from $C_{\mathrm{empty}}$ on $\delta U_0 = \emptyset$ ($S = 0$) reaches $C_{\mathrm{empty}}$ on $\delta U_{L^3} = \emptyset$ ($S = 0$) only if $0 = \sum_{k=1}^{L^3} \eta b_{v_k} = \eta\sum_{v \in V} b_v$, i.e., $\sum_{v \in V} b_v = 0$. Conversely, when $\sum_{v \in V} b_v = 0$, solving $\partial z = b$ on a spanning tree with $u_f = 0$ everywhere defines a global compatible family $(\alpha_v)_{v \in V}$ whose restrictions to all cuts witness a reachable chain from $C_{\mathrm{empty}}$ to $C_{\mathrm{empty}}$ in every retained frame. Accepting if some retained frame reaches $C_{\mathrm{empty}}$ at $k = L^3$ is therefore exact.

\begin{proof}[Proof of Theorem~\ref{thm:width-eval}(3)]
Here are details of the translation into Definition~\ref{def:choiceless-semantics}. A bounded existential test is nonemptiness of a comprehension of $\emptyset$ guarded by the test. This also defines membership by equality with a range element. Use tagged Kuratowski pairs for records and sets of records for tables. Coordinate, predecessor and difference queries are filters followed by $\mathsf{Unique}$ on the set of returned values when this value is unique. Products use nested comprehensions and union, branches use complementary guards on a singleton range, and bounded-arity arithmetic in $\F$ uses finite truth tables. The ordered indices are finite ordinals: one forms a successor by adjoining the ordinal to itself, counts predecessors to assign positions, and performs finite addition by counting tagged disjoint copies. All required coordinate ranges can be bounded by a fixed multiple of $N$. Distance shells store the pairs already reached with their first distances and extend only to new pairs.

A loop stores a cursor, table and completion bit, starting with an initialization step from $\emptyset$ and repeating its state after completion. The first loop for each cut appends the transition records, open-label maps and difference tables at successive edges. A quotient class is the set of all pool elements equivalent to a given one, formed for every pool element. For two classes store the unique difference value obtained by filtering the pool-pair table on membership in those classes. No representative needs to be selected. A second loop for each neighboring pair of cuts and each $\alpha$ stores the reachable pairs by filtering pairs of transitions as above and projecting to their targets. A final loop on the vertex order propagates the completed classes. The tables for different cuts, frames and configurations are collected by comprehensions. This is a fixed nesting of terms and loops. Each iteration occurrence has a polynomial number of cursor advances, bounded by $O(N^2)$ including initialization and the terminal check.

By Lemma~\ref{lem:open}, $|\mathcal C_t|\le 3\cdot 9^{12L}$ and $|B_t|\le 3^9 |\mathcal C_{t-1}|\le 3^{24L+10}$. A class contains records pointing to predecessor classes and states. Old classes and all their descendants count once in the trace, even when referenced in many records. Each stage uses finitely many fixed-arity products of the current pools, tables and polynomial index ranges. Their sizes, and the numbers of guard and body evaluations needed to filter and project them, are bounded by a fixed polynomial in $N$ and $3^{24L+10}$. Intermediate tuples add a bounded number of sets per tuple. A comprehension adds one new set per activation beyond its body values, and union and selection reuse existing descendants. Cardinality introduces at most the range size plus one ordinals. At the next stage the stored tables still consist of class, transition, label and difference records or reachable pairs, with at most polynomially many previous stages retained. Thus these bounds do not iterate a polynomial on the full hereditary size. Summing over all stages, prefixes, frames and local configurations, with only fixed loop nesting, gives $|\mathcal T(\psi,\A_b)|\le 3^{C_2 L}$. Since $N\ge L^3$, taking $C_1>C_2$ ensures the cutoffs in Theorem~\ref{thm:width-eval}(3) never truncate this evaluation.
\end{proof}

\subsection{Low-descendant realization of the sharp cube support}\label{subsec:low-tc-sharp}

\begin{proposition}[Controlled-descendant extremal witness]\label{prop:low-tc-sharp}
For every $L \ge 2$ and $b \in \F^V$ on $V = V_{L,L,L}$, there exists $X_S \in \HF(\A_b)$ with $|\TC(X_S)| = 3^{O(L)}$ whose $H$-stabilizer has index $3^{L+1}$ and requires $L\lfloor L/2 \rfloor$ supporting atoms of either sort.
\end{proposition}

\begin{proof}
Put $m_0 = \lfloor L/2 \rfloor$ and $r = L - m_0 = \lceil L/2 \rceil$. Consider the flat $z$-cut $\delta U$ at $z = r - 1$ ($U = \{v \in V : v_3 \le r-1\}$) and run the single-cut class construction of Section~\ref{subsec:cut-table} across the $L m_0$ edges $R = \{((x,y,r-1), 3) : 0 \le x < L,\ r \le y < L\}$, scanning rows in decreasing order $y = L-1,\dots,r$ and increasing $x = 0,\dots,L-1$ within each row, then stopping at $R$. In the current row, suppose $i$ of its $L$ edges have been scanned. At most $L-i$ open faces abut the preceding row, at most $i$ abut the following row and at most one lies between successive columns. Thus at most $L+1$ faces are open, so all classes built up to $R$ have total transitive closure $3^{O(L)}$. At the stop $R$, every $xz$-face has either both or neither of its $z$-edges in $R$, while a $yz$-face $((x,y,r-1), 2, 3)$ has exactly one edge in $R$ if and only if $y = r-1$ (its unique processed edge being $e_x = ((x,r,r-1), 3)$ with $c^{f_x}_{e_x} = +1$). Thus the open faces at $R$ are precisely the $L$ active faces $f_x = ((x, r-1, r-1), 2, 3)$ ($0 \le x < L$) of the extremal cochain $\ell = \one_R$ ($\lambda = \ell|_K$). Fix a one-dimensional subspace $L_x \subset \F^2$ for each $0 \le x < L$, set $U_P = \prod_{x=0}^{L-1} L_x \times \prod_{f \notin \{f_0,\dots,f_{L-1}\}} \F^2 \le P$, and define externally $X_S$ to be the set of all attained classes $C$ at $R$ satisfying $S_R(C) = 0$ and $u_{f_x}(C) \in L_x$ for all $0 \le x < L$ (all $3^L$ such label tuples occur at $S_R = 0$). Because the class partition is $H$-equivariant and closed-face corrections cancel in $S_R$, $(a,k) \in H$ maps a class with invariants $((u_{f_x}), S_R)$ to the class with invariants $((u_{f_x} + a_{f_x}),\; S_R - \lambda(k) - \tfrac{1}{2}\sum_{x=0}^{L-1}\omega(a_{f_x}, u_{f_x}))$. Preserving $u_{f_x} + a_{f_x} \in L_x$ for all $u_{f_x} \in L_x$ forces $a \in U_P$; for $a \in U_P$ and $u_{f_x} \in L_x$, one-dimensionality gives $\omega(a_{f_x}, u_{f_x}) = 0$, so preserving $S_R = 0$ holds if and only if $\lambda(k) = 0$. Hence $\Stab_H(X_S) = U_P \times \ker\lambda$ of index $3^{L+1}$, and the $Lm_0$ disjoint circuits in the $yz$-planes, one per $x$ and $0\le j<m_0$ with square $[r-1-j,r+j]^2$, each read exactly one marked edge. They force atom support at least $L\lfloor L/2\rfloor$.
\end{proof}

\section{Bounded-degree flag two-complexes and graph sections}\label{sec:flag}

\subsection{A homogenized local linear system}\label{subsec:homog-system}
On $V = V_{L,L,L}$ ($L \ge 2$), homogenize the linear consistency system of~\cite[Section~1.1]{openaiCPT2026} over $\F$ using variables $\lambda_\alpha$ ($\alpha \in \bigsqcup_{v \in V} X_v$), $\mu_s$ ($s \in \bigsqcup_{e \in E} Y_e$), and $c_v$ ($v \in V$). For $v \in V$, $e \in \starv(v)$, $\alpha \in X_v$, and $s \in Y_e$, write $C(s,\alpha) \in \F$ for the difference~\eqref{eq:delta} from $s$ to $y_e(\alpha)$. Form the homogeneous system $M_b$ consisting of
\begin{equation}\label{eq:matrix}
\begin{aligned}
  \sum_{\alpha \in X_v} \lambda_\alpha - c_v &= 0 \quad (v \in V),\qquad
  c_v - c_w = 0 \quad (e = (v \to w) \in E),\\
  \mu_s - \sum_{\alpha \in X_v} C(s,\alpha)\,\lambda_\alpha &= 0 \quad (v \in V,\ e \in \starv(v),\ s \in Y_e).
\end{aligned}
\end{equation}
Every row has length at most $3^{29} + 1$, and every variable appears in boundedly many rows.

\begin{lemma}[Homogenized nullity and marked generator]\label{lem:rank}
The right kernel of $M_b$ over $\F$ has dimension
\begin{equation}\label{eq:nullity}
  r_b = \sum_{v \in V}\bigl(|X_v| - 2|F(v)| - \deg(v)\bigr) + 2|F| + |E| - |V| + 1 + \one_{\sum_{v\in V} b_v = 0}.
\end{equation}
In the quotient $\mathcal{G}_b$ of the $\F$-vector space on the variables by the row span of $M_b$, every class $[c_v]$ vanishes if and only if $\sum_{v \in V} b_v \ne 0$.
\end{lemma}

\begin{proof}
At each $v \in V$, define the moment map $\Pi_v(\lambda|_{X_v}) = (\tilde{c}_v, (U_{v,f})_{f \in F(v)}, (Z_{v,e})_{e \in \starv(v)})$ by $\tilde{c}_v = \sum_{\alpha \in X_v}\lambda_\alpha$, $U_{v,f} = \sum_{\alpha \in X_v}\lambda_\alpha u_f(\alpha)$, and $Z_{v,e} = \sum_{\alpha \in X_v}\lambda_\alpha z_e(\alpha)$. As $\alpha$ ranges over $X_v$, $(1, (u_f(\alpha)), (z_e(\alpha)))$ fills the entire affine slice $\tilde{c}_v = 1$ of the subspace $H_v = \{\sum_{e \ni v}\epsilon_{ve}Z_{v,e} = b_v\tilde{c}_v\}$, so $\im(\Pi_v) = H_v$ has dimension $2|F(v)| + \deg(v)$ and $\dim\ker(\Pi_v) = |X_v| - 2|F(v)| - \deg(v)$. Connectedness of $(V,E)$ forces $c_v = c$ for all $v \in V$. For $s = (e, u, z) \in Y_e$ at $e \in \starv(v)$, the consistency row of~\eqref{eq:matrix} reads
\[
  \mu_s = Z_{v,e} - zc - \tfrac{1}{2}\sum_{f \in F(e)} c^f_e\,\omega(u_f, U_{v,f}).
\]
Agreement of the two endpoint expressions for $\mu_s$ across $e = (v \to w)$ for all $(u,z)$ cancels $-zc$; testing $u = 0$ gives $Z_{v,e} = Z_{w,e} =: Z_e$, and varying one $u_f \in \F^2$ at a time gives $U_{v,f} = U_{w,f}$ by nondegeneracy of $\omega$ and $c^f_e \ne 0$. Because the boundary of each square $f \in F$ is connected, $U_{v,f}$ reduces to one free vector $U_f \in \F^2$ per face (dimension $2|F|$), while $(c, Z)$ satisfies $\partial Z = cb$, contributing $|E| - |V| + 1$ when $\sum_v b_v \ne 0$ (forcing $c = 0$) and $|E| - |V| + 2$ when $\sum_v b_v = 0$ ($c \in \F$ arbitrary). Every compatible moment tuple lifts independently across $\Pi_v$ and forces $\mu_s$, proving~\eqref{eq:nullity}. As $\mathcal{G}_b^* \cong \ker M_b$, $[c_v] = 0$ in $\mathcal{G}_b$ if and only if $c_v = 0$ on $\ker M_b$, i.e., $\sum_{v \in V} b_v \ne 0$.
\end{proof}

\subsection{Product scaffold, disk attachments, and flag subdivision}\label{subsec:product-flag}
Let $A$ be the regular two-dimensional cell complex obtained from the cubical two-skeleton of $[0,L-1]^3$ by bisecting each grid edge $e \in E$ at a midpoint anchor (yielding $0$-cells $V \sqcup E$ and half-edges $\{v,e\}$ for $e \in \starv(v)$) and filling each unit square $f \in F$ with an octagonal $2$-cell. As the two-skeleton of the subdivided cubical box, $A$ is connected and simply connected~\cite[Proposition~1.26]{hatcher2002}, hence so is $A \times A$ and its cellular two-skeleton $(A \times A)^{(2)}$. Form a simply connected two-dimensional simplicial scaffold $S_0$ by coning each polygonal $2$-cell $\sigma$ of $(A \times A)^{(2)}$ (a $4$-cycle $h_1 \times h_2$ or $8$-cycle $\{u\}\times\partial f$, $\partial f \times \{w\}$) to a fresh private center $z_\sigma$. Anchor $c_v$ and $\{\lambda_\alpha : \alpha \in X_v\}$ at $v \in V$, and $\{\mu_s : s \in Y_e\}$ at $e \in E$.

At each ordered anchor pair $(u,w) \in (V \sqcup E)^2$, attach two lists of oriented $3$-cycles (edges only, each using two fresh private vertices) based at $(u,w)$: first-list loops $\ell^{(1)}_{u,w,\xi}$ for all variables $\xi$ anchored at $u$, and second-list loops $\ell^{(2)}_{u,w,\zeta}$ for all variables $\zeta$ anchored at $w$. Specify closed edge walks of length at least~$3$ for the following relation disks:
\begin{enumerate}
\item \emph{Parallel transport and diagonal glue:} along each ordered adjacent anchor pair $(w,w')$ in $A$ (both orientations included), $\ell^{(1)}_{u,w,\xi}\cdot((u,w)\to(u,w'))\cdot(\ell^{(1)}_{u,w',\xi})^{-1}\cdot((u,w')\to(u,w))$ (length~$8$); analogously for $\ell^{(2)}_{u,w,\zeta}$ along $(u,u')$ in the first coordinate; and at $(u,u)$, $\ell^{(1)}_{u,u,\xi}\cdot(\ell^{(2)}_{u,u,\xi})^{-1}$ (length~$6$).
\item \emph{Abelian exponent-$3$ relations:} at every $(u,w)$, every commutator $[\ell^{(1)}_{u,w,\xi}, \ell^{(2)}_{u,w,\zeta}]$ (length~$12$); at every $(u,u)$, $(\ell^{(1)}_{u,u,\xi})^3$ (length~$9$).
\item \emph{Rows of $M_b$:} at $(v,v)$, normalization $\sum_{\alpha \in X_v}\lambda_\alpha - c_v$ using $\ell^{(1)}$; at $(v,e)$ ($e \in \starv(v)$, $s \in Y_e$), consistency $\mu_s - \sum_{\alpha \in X_v, C(s,\alpha)\ne 0} C(s,\alpha)\lambda_\alpha$ using $\ell^{(2)}_{v,e,\mu_s}$ and $\ell^{(1)}_{v,e,\lambda_\alpha}$ (always containing $\mu_s$, so at least one loop, walk length $\ge 3$); at $(v,w)$ for every ordered adjacent grid vertex pair $\{v,w\} \in E$, $\ell^{(1)}_{v,w,c_v}\cdot(\ell^{(2)}_{v,w,c_w})^{-1}$ (length~$6$). For normalization and consistency rows, include \emph{every} linear ordering of the nonzero signed terms as a separately indexed disk (reading $\pm 1 \in \F$ as loop exponents $\pm 1$).
\end{enumerate}
Choose paths in $S_0$ from a basepoint to the anchors. Since $S_0$ is simply connected, the based generators corresponding to the added loops do not depend on these paths. By van Kampen's theorem and the cell-attachment formula~\cite[Theorem~1.20 and Proposition~1.26]{hatcher2002} they freely generate before the disks are attached. Transport along the connected anchor graph identifies all copies of a given variable within a list. Diagonal glue then identifies the two lists. Each pair of variables has copies of opposite lists at their ordered anchor pair, so all generators commute. The cubes give exponent dividing three. The remaining relations are precisely the rows of $M_b$ with repetitions, giving fundamental group $\mathcal{G}_b \cong \F^{r_b}$. Notice $|\mathcal{G}_b| = 3^{r_b}$ is a square if and only if $r_b$ is even, which differs between $b = 0$ and $b = \one_o$ since $r_0 - r_{\one_o} = 1$.

To realize each relation disk $D$ with closed walk $(v_0,v_1,\dots,v_{L_D-1},v_0)$ ($L_D \ge 3$, $v_i \ne v_{i+1}$) simplicially without multi-edges or unintended identifications even on backtracks, introduce $2L_D + 1$ private vertices $t_{D,i}, s_{D,i}$ ($0 \le i < L_D$) and $c_D$, and for each step $i$ ($j = (i+1)\bmod L_D$) add the four strip triangles coning the $4$-cycle $(v_i, v_j, t_{D,j}, t_{D,i})$ to $s_{D,i}$ together with the cap triangle $\{c_D, t_{D,i}, t_{D,j}\}$. This is the mapping cylinder of the simplicial map from the private $t$-polygon to the walk, capped on its free end. Distinct strips have distinct centers. A radial edge $\{v_i,t_{D,i}\}$ is shared only by its two neighboring strips, and repeated bottom edges are identified exactly in the target. Thus even an immediate reversal makes no extra identification. The annulus and cap constitute a disk attached by the specified walk.

Every vertex of the resulting two-dimensional simplicial complex $X_b$ has bounded incidence (at most a large absolute constant from the $\le (3^{29}+1)!$ row orderings) and $|V(X_b)| = \Theta(L^6)$. Let $K_{L,b} = \sd(X_b)$ be its barycentric subdivision and $G_{L,b} = K_{L,b}^{(1)}$ its $1$-skeleton ($n = |V(G_{L,b})| = \Theta(L^6)$, maximum degree $\le D$). Because strict simplex inclusion $\tau_0 \subsetneq \cdots \subsetneq \tau_k$ ($|\tau_r| \in \{1,2,3\}$) is transitive and asymmetric, $K_{L,b}$ is the two-dimensional flag complex of $G_{L,b}$. Marking the six barycentric vertices of $\ell^{(1)}_{o,o,c_o}$ in cyclic order gives an induced six-cycle, nullhomotopic in $K_{L,\one_o}$ and of order~$3$ in $K_{L,0}$ by Lemma~\ref{lem:rank}. On the promised class ($\pi_1(K) \cong \F^r$), the degree-one Hurewicz theorem and reduction modulo three~\cite[Theorems~2A.1 and~3A.3]{hatcher2002} identify $\pi_1(K) \xrightarrow{\sim} H_1(K;\F)$, so enumerating triangles of $G$ ($O(D^2 n)$ triples) and performing $\F$-Gaussian elimination decides both square order and marked-cycle nullhomotopy in ordinary polynomial time.

\subsection{Direct local-data verification on the flag graphs}\label{subsec:flag-local}
The action~\eqref{eq:edge-action} preserves $C(s,\alpha)$ and permutes the indexed loops and row disks. We use every ordering, so it carries each indexed word to a word with the same length, exponents and step indices. It fixes $S_0$, the $c_v$-loops and the marked cycle pointwise. It therefore acts by automorphisms of the subdivided graph, with or without the markings.

First check equal sizes, even for small $L$. All variable counts at each anchor are charge independent. At fixed $v,e,s$ the values $C(s,\alpha)$ are equidistributed as $\alpha$ runs through $X_v$. Indeed, translating the scalar on $e$ by one and compensating on any other incident edge permutes $X_v$ and adds one to the value. Hence every corresponding consistency row has the same number of omitted terms on both inputs. The loop counts, numbers of indexed disks and walk lengths agree. Each length-$l$ disk adds $2l+1$ vertices, $7l$ edges (the radial, polygon and cap edges and four spokes per strip) and $5l$ triangles, independently of the walk. Barycentric subdivision has one vertex per nonempty simplex, so the two final graphs have the same size.

For the local comparison take $L>6$, which suffices for the asymptotic claim. Partition the vertices before subdivision by scaffold position or by loop and disk type, anchor data, length and private vertex index. In a loop distinguish its two new vertices and the variable sort. In a disk fix the relation type and the positions and signs of the term sorts, allowing their configuration and edge-state indices to vary subject to the defining word constraints. Assign the union of the full stars for configuration slots and the single edges for edge-state slots. Each row uses at most one star, including every slot of a consistency row with omitted zero terms. Commutators use at most two stars, giving at most $12$ edges in any block. The vertices of a simplex lie in distinct blocks: scaffold vertices are singletons, each loop edge has distinct endpoint indices or an anchor, and the private strip and cap indices separate all new adjacent vertices.

Group the vertices of $G_{L,b}$ by the sets of blocks of their constituent simplices. A simplex has at most three vertices, so the combined footprint $T$ has size at most $36<L^2$. Given $p\in P_T$, relabel each slot by the corresponding restriction of $p$ as in Section~\ref{subsec:local-shifts}. At a consistency row the full star shift bijects all of $X_v$ and preserves $C(s,\alpha)$ for every entry, including those omitted, since both states on $e$ receive the same scalar increment. Thus relabeling preserves exactly the legal indexed words. Every simplex using a private disk vertex is determined by that word and the incidence indices. Bottom edges without a private vertex are already scaffold or loop edges and impose no further condition. Relabeling therefore respects simplices, has inverse given by the reverse shift and satisfies~\eqref{eq:block-equivariance} on every block. A common shift on a pair preserves and reflects strict inclusion, and the marked vertices have empty footprint. This verifies Definition~\ref{def:local-conditions} with $d_0=36$ for the tail of the sequence. Proposition~\ref{prop:cost} gives the claimed $3^{\Omega(n^{1/6})}$ bounds.

\subsection{Quadratic cell cost of the group promise and the homology variant}\label{subsec:cup-homology}

\begin{proposition}[Torus cup-product lower bound]\label{prop:cup-bound}
Every connected finite CW two-complex $K$ with $\pi_1(K) \cong \F^r$ has at least $\binom{r}{2}$ two-cells.
\end{proposition}

\begin{proof}
By Hurewicz and universal coefficients~\cite[Theorems~2A.1, 3.2 and~3A.3]{hatcher2002}, $H_1(K;\F) \cong \F^r$ and $H^1(K;\F) \cong H_1(K;\F)^*$. Choose based loops $\gamma_1,\dots,\gamma_r : (S^1,1) \to (K,x_0)$ forming a basis of $\pi_1(K)$ and dual classes $\alpha_1,\dots,\alpha_r \in H^1(K;\F)$. For each $1 \le i < j \le r$, $[\gamma_i, \gamma_j] = 1$ in $\pi_1(K)$, so $\gamma_i \vee \gamma_j : S^1 \vee S^1 \to K$ extends across the $2$-cell of $T^2 = S^1 \times S^1$ to $f_{ij} : T^2 \to K$. In $H^*(T^2;\F)$ with generator basis $e_1, e_2 \in H^1(T^2;\F)$ and fundamental class $[T^2] \in H_2(T^2;\F)$ ($\langle e_1 \smile e_2, [T^2] \rangle = 1$)~\cite[Example~3.7 and Proposition~3.10]{hatcher2002}, naturality gives $f_{ij}^*(\alpha_k \smile \alpha_l) = (\delta_{ki}e_1 + \delta_{kj}e_2)\smile(\delta_{li}e_1 + \delta_{lj}e_2) = \delta_{ki}\delta_{lj}(e_1\smile e_2)$ for $1 \le k < l \le r$ (since $i < j$ and $k < l$ exclude $k = j, l = i$). Pairing $\{\alpha_k \smile \alpha_l\}_{k<l}$ against $\{(f_{ij})_*([T^2])\}_{i<j}$ yields the $\binom{r}{2}\times\binom{r}{2}$ identity matrix, so $\#(2\text{-cells}) = \dim_{\F} C^2(K;\F) \ge \dim_{\F} H^2(K;\F) \ge \binom{r}{2}$.
\end{proof}

Since $r_b = \Theta(L^3)$ and a degree-$D$ simplicial complex on $n$ vertices has $O(D^2 n)$ triangles, $n = \Omega(L^6)$ is unavoidable for bounded-degree realizations of these ranks. The group promise alone imposes no relation between $r$ and $L$.

\begin{proof}[Proof of Theorem~\ref{thm:flag}(2)]
Replace $(A \times A)^{(2)}$ by one copy of $A$ with each octagon coned individually ($O(L^3)$ vertices), attach one oriented $3$-cycle $\ell_{u,\xi}$ at anchor $u \in V \sqcup E$ per variable $\xi$, omit commutator and copy disks, and attach simplicial mapping-cylinder disks for all orderings of the rows of $M_b$ (conjugating $\ell_{e,\mu_s}$ to $v$ along the half-edge $v \to e$ in consistency rows, and $\ell_{w,c_w}$ to $v$ along $v \to e \to w$ in both orientations for $e = \{v,w\} \in E$). Because $\pi_1(A) = 1$ implies $H_1(A;\F) = 0$ and conjugating stems cancel in $H_1(-;\F)$, barycentric subdivision yields connected bounded-degree flag two-complexes $\widetilde{K}_{L,b}$ on $n = \Theta(L^3)$ vertices with $H_1(\widetilde{K}_{L,b};\F) \cong \mathcal{G}_b \cong \F^{r_b}$ and marked six-cycle $[c_o]$. The same count of nonzero terms, with fixed additional stem lengths, gives equal sizes for all $L$. Only one configuration star can occur in a disk. For $L>6$ the local-data verification of Section~\ref{subsec:flag-local} applies verbatim ($d_0 = 18$), and Proposition~\ref{prop:cost} gives exponent $L = \Theta(n^{1/3})$.
\end{proof}

\subsection{Strict versus homotopy sections of bipartite graph maps}\label{subsec:graph-sections}

\begin{proof}[Proof of Theorem~\ref{thm:flag}(3)]
Let $B = (V, E_{\mathrm{undir}})$ be the simple cube graph on $V = V_{L,L,L}$ and let $J_b$ have vertex set $\bigsqcup_{v \in V} X_v(\A_b)$, joining $\alpha \in X_v$ and $\alpha' \in X_w$ whenever $e = \{v,w\} \in E$ and $y_e(\alpha) = y_e(\alpha')$; encode $p : J_b \to B$ by sort diagonals $S_J, S_B$, symmetric adjacencies $E_J, E_B$, and projection $P(\alpha, v)$ ($n = |V(J_b)| + |V| = \Theta(L^3)$). Both $B$ and $J_b$ are bipartite (pulling back coordinate-sum parity from $B$) and have bounded degree ($\le 6$ on $B$, $\le 6\cdot 3^{29}$ on $J_b$); $p$ is locally surjective on neighborhoods because one prescribed edge state at $w$ leaves $\deg(w) - 2 \ge 1$ free scalar at $w$ to absorb $b_w$. Within any fiber $X_v$, changing one face vector $u_f$ ($|\{e \in \starv(v) : e \in f\}| = 2 < 3 \le \deg(v)$) or adjusting scalars on two edges while preserving divergence leaves at least one incident state $y_{e^*}$ fixed, hence connects consecutive configurations in two steps through any neighbor over $e^*$; the first moves set the face vectors independently and the second span the scalar kernel by compensating on one fixed edge. With local surjectivity and connectedness of $B$, this proves $J_b$ is connected.

Every simple cycle $C = (v_0,v_1,\dots,v_{k-1},v_0)$ in $B$ lifts to a closed walk in $J_b$ from any prescribed $\alpha_0 \in X_{v_0}$: extend $\alpha_0$'s face vectors on $F(v_0)$ by zero to all of $F$, keep $\alpha_0$'s scalars on the two cycle edges at $v_0$ and set remaining cycle-edge scalars to~$0$, and at each $v_j$ ($1 \le j \le k-1$, which has degree~$2$ in the simple cycle $C$ and $\deg_B(v_j) \ge 3$) absorb $b_{v_j}$ on an off-cycle edge of $\starv(v_j)$ (chords of $C$ require no agreement). Fix a spanning tree $T_{\mathrm{sp}} \subseteq B$ rooted at $v_*$ and $\tilde{v}_* \in X_{v_*}$; for each off-tree edge $e \notin T_{\mathrm{sp}}$ with fundamental cycle $P_e \cdot C_e \cdot P_e^{-1}$, lift the tree stem $P_e$ from $\tilde{v}_*$ to $\tilde{P}_e$ ending at $\alpha_{u_e}$, lift $C_e$ closed at $\alpha_{u_e}$ to $\tilde{C}_e$, and map $|T_{\mathrm{sp}}|$ constantly to $\tilde{v}_*$ and each $|e|$ ($e \notin T_{\mathrm{sp}}$) along $\tilde{P}_e \cdot \tilde{C}_e \cdot \tilde{P}_e^{-1}$ to obtain a continuous map $s : |B| \to |J_b|$ satisfying $p \circ s \simeq \mathrm{id}_{|B|}$. Indeed the projection of this map acts identically on the free generators given by the rooted fundamental cycles. Equivalently, after contracting the tree, each circle maps once around itself with the chosen orientation~\cite[Propositions~0.17 and~1A.2]{hatcher2002}. A strict graph section $\sigma : V(B) \to V(J_b)$ chooses a globally compatible family $(\alpha_v)_{v \in V}$, equivalently $(u_f)_{f \in F} \in (\F^2)^F$ and $z \in \F^E$ with $\partial z = b$, of count $3^{2|F|+|E|-|V|+1}$ (odd) if $\sum_v b_v = 0$ and $0$ (even) otherwise. Assigning footprints $T_{\{v\}} = \emptyset$ on $V(B)$ and $T_{X_v} = \starv(v)$ on $V(J_b)$ ($d_0 = 6$) verifies Definition~\ref{def:local-conditions}. In fact the action fixes the base, and shifting both endpoints on a common edge preserves and reflects equality of their full states, while the projection only reads the block. Thus Proposition~\ref{prop:cost} gives the $3^{\Omega(n^{1/3})}$ bounds.
\end{proof}

\begin{remark}[Scope boundaries and witnessed choice]\label{rem:scope-wsc}
The evaluation lower bounds in Theorems~\ref{thm:width-eval}(2) and~\ref{thm:flag} count set-theoretic objects for fixed choiceless syntax on \emph{unordered} inputs. A total order eliminates nontrivial order-preserving automorphisms. The width bound counts variable names, and Proposition~\ref{prop:cup-bound} counts two-cells. The linear algebra tests above concern the specified promises. No complexity upper bound for arbitrary graph maps follows from this construction. On the \emph{original} eight-relation vocabulary of $\A_b$, if one assumes the all-input guards, history witnesses, and resource bounds of~\cite[Proposition~4.4 and Section~5.3]{openaiWSC2026}, the single-call witnessed-choice tree test there decides $\sum_{v \in V} b_v = 0$ (hence strict section existence for $\A_b$) for arbitrary $b \in \F^V$ by subtracting prescribed off-tree divergence before solving on the parameter tree; because those upstream guards are not re-proved here and the eight-relation coordinates are not recoverable from an arbitrary graph map $p : J \to B$, no witnessed-choice theorem is asserted in this paper.
\end{remark}

\section{Verification and reproducibility}\label{sec:verification}

The mathematical results of this paper---Theorems~\ref{thm:first-crossing}--\ref{thm:flag}, Propositions~\ref{prop:width}, \ref{prop:hom}, \ref{prop:cost}, \ref{prop:low-tc-sharp}, and~\ref{prop:cup-bound}, and Lemmas~\ref{lem:union}, \ref{lem:cube-slice}, \ref{lem:giant-coset}, \ref{lem:transport}, \ref{lem:open}, and~\ref{lem:rank}---do not depend on computations. As a private regression check on the discrete constructions, orientation signs, and boundary cases, the standalone offline Python~3 script \texttt{verify\_h25.py} accompanying the private review evidence executes five deterministic finite-control suites with assertions enabled and zero external dependencies:
\begin{enumerate}
\item \emph{Primal $\F$ common-support exhaustion:} column-reduces the primal curl matrix directly over $\F$ (without dual-box geometry) and tests the attainable curl lines and minimizes unions of representative supports up to the predicted bound across $242{,}691$ face sets on six rectangular and cubic boxes---$(2,2,2)$, $(3,3,3)$, $(4,4,4)$ through $t = 3$, $(3,2,4)$, $(3,3,4)$, and $(4,2,4)$---checking the corresponding instances of Theorem~\ref{thm:first-crossing} (including rejection of $\lfloor s^2/4 \rfloor$ at $t = s$ and $24$ two-dimensional curl spaces), together with $1{,}001$ extremal circuit-disjointness and curl checks across all ordered box triples $2 \le s \le m \le n \le 12$ and $2 \le t \le s$.
\item \emph{Cube slices, rings, and dual strips:} checks vertex-disjointness and unit circulations of the $L\lfloor L/2 \rfloor$ detecting rings on cubes of all sides $2 \le L \le 14$, the exact expectation identity $\sum_{p,q}|T_{p,q}(\{f\})| = 2Lj(L-j)$ on all $840$ single face marks for $2 \le L \le 6$ plus $40$ simultaneous cochain pairs in Lemma~\ref{lem:cube-slice}, and relative dual-strip curl reconstruction on $102$ sparse cochains with $t < L$.
\item \emph{Shift cosets:} verifies giant-component uniqueness, coset independence of $w \in G_T$, and all $804$ restriction surjections across the $299$ edge subsets of $V_{2,2,2}$ of size at most~$3$ ($8$ proper cosets), plus failure of the giant component on a $4$-edge parallel cut ($|T| = L^2 = 4$).
\item \emph{Matrix nullities, evaluation guards, and mapping-cylinder cones:} checks the local moment ranks and reduced system of Lemma~\ref{lem:rank} on $V_{2,2,2}$ (glued dimensions $18$ vs.~$17$, full nullities $52{,}434$ vs.~$52{,}433$ for $55{,}404$ atoms and $55{,}412$ variables including the eight $c_v$), $4 \times 243^2$ left-translation checks on~\eqref{eq:delta}, $6{,}400$ exhaustive comparisons of the current-state guard and $P+1$ step semantics in Definition~\ref{def:choiceless-semantics} (including repeated-descendant DAG sharing $|\TC(\{\emptyset,\{\emptyset\}\})| = 2$), and Euler-characteristic and $\F$-first-homology checks on the $5L_D$-triangle strip-cone disk attachments for singletons, cubes, immediate backtracks, and inverses.
\item \emph{Double-sweep components:} verifies that exactly $2$ of the $8$ axis reflections pass the kernel sign filter of Section~\ref{subsec:frames-signs}, tests $8{,}000$ open-face difference updates against~\eqref{eq:open} on flat cuts (detecting $5{,}266$ failures when the $\omega$-correction is omitted), checks the scalar projection of the join recurrence (without implementing the full set-term evaluator), yielding acceptance on the $2{,}187$ zero-sum charge vectors among all $6{,}561$ cube charges $b \in \F^{V_{2,2,2}}$, and verifies the open-face peak across all lexicographic vertex prefixes on sides $2 \le L \le 9$ (attaining peaks $4,7,8,9,10,11,12,13 \le 12L$).
\end{enumerate}
The private formalization companion outside the manuscript archive maps every numbered definition, theorem, proposition, lemma, equation, table, and figure of this revision to its open formal obligations.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}